%% file: c122_manuscript.tex
\documentclass[10pt,twocolumn]{article}
\usepackage[letterpaper,margin=0.72in,columnsep=0.25in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,booktabs,array,tabularx,graphicx}
\IfFileExists{newtxtext.sty}{\usepackage{newtxtext,newtxmath}}{\IfFileExists{txfonts.sty}{\usepackage{txfonts}}{\usepackage{lmodern}}}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{cleveref}
\graphicspath{{figures/}}
\hypersetup{pdftitle={Catalytic preparation of Chern bands: purity plateaus, locality boundaries, and error bounds},pdfauthor={Mark Gladden},pdfsubject={Catalytic Chern-band preparation, locality boundaries, and conditioned error bounds}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\ran}{ran}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\Ch}{Ch}
\DeclareMathOperator*{\esssup}{ess\,sup}
\newcommand{\T}{\mathbb T}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}

\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}

\newcommand{\dd}{\mathrm d}

\newcommand{\op}{\mathrm{op}}
\newcommand{\distT}{\mathsf T}
\makeatletter
\renewcommand\section{\@startsection{section}{1}{\z@}
  {-3.5ex \@plus -1ex \@minus -.2ex}{2.3ex \@plus .2ex}
  {\normalfont\Large\bfseries\raggedright\hyphenpenalty=10000\exhyphenpenalty=10000}}
\renewcommand\subsection{\@startsection{subsection}{2}{\z@}
  {-3.25ex \@plus -1ex \@minus -.2ex}{1.5ex \@plus .2ex}
  {\normalfont\large\bfseries\raggedright\hyphenpenalty=10000\exhyphenpenalty=10000}}
\renewcommand\subsubsection{\@startsection{subsubsection}{3}{\z@}
  {-3.25ex \@plus -1ex \@minus -.2ex}{1.5ex \@plus .2ex}
  {\normalfont\normalsize\bfseries\raggedright\hyphenpenalty=10000\exhyphenpenalty=10000}}
\makeatother
\title{Catalytic preparation of Chern bands:\\purity plateaus, locality boundaries, and error bounds}
\author{Mark Gladden\\\small EQP AI, independent research laboratory\\\small\href{https://eqp.ai}{eqp.ai}}
\date{7 November 2026}
\begin{document}
\twocolumn[\maketitle
\begin{abstract}
A returned fermionic resource can enable a local Gaussian operation to prepare a Chern band from an atomic state. We characterize this possibility for translation-invariant, particle-number-conserving operations at fixed finite orbital number per cell. For one catalyst orbital, exact joint return is possible for every prescribed analytic two-band Chern projector if and only if the occupation has an occupied and an empty open plateau. Both a Fermi sea and suitable smooth mixed occupations meet this criterion; finite-temperature Gibbs occupations do not. For globally $C^2$ control and target projectors, and any finite number of catalyst bands, exact Chern change is forbidden when the converter and input projector, or independently the catalyst covariance, lie in an admissible quasianalytic class. The proof reduces the active covariance to a projector and cancels its singular contribution in a bounded Chern transgression. For spatial tails $\exp\{-ar/\log^\gamma(e+r)\}$, this gives an exact boundary at $\gamma=1$: conversion is forbidden for $0\le\gamma\le1$ and achievable with suitable scalar resources for every fixed $\gamma>1$. We also derive explicit covariance-error floors, retaining transfer conditioning for matrix occupations, and finite-size joint-state guarantees for compilation, finite temperature, and reuse. These bounds quantify different tasks and do not assert optimal circuit depth.
\end{abstract}
\vspace{0.8em}]

\input{model_and_scalar.tex}
\input{regularity_boundary.tex}
\input{approximation.tex}
\input{implementation_and_discussion.tex}
\input{verification.tex}

\clearpage\onecolumn
\appendix
\input{construction_appendix.tex}

\input{regularity_appendix.tex}
\input{quantitative_appendix.tex}
\input{factor_appendix.tex}
\input{compilation_appendix.tex}
\input{state_error_appendix.tex}

\section*{Author contributions and use of AI}
Mark Gladden directed the research through EQP AI and developed the AbPh prototype workflow. Its narrative prompts were heuristics, not evidence; their effectiveness is not tested here. OpenAI models contributed substantively to derivations, proof drafts, code, literature comparison, criticism, formalization, and writing. ChatGPT with GPT-6 Astra Pro and parallel AI analyses revised the retained research. The historical blind assessment covers Original--DRE3 only. This review is an AI assessment, not external human peer review. The author retains responsibility for the claims and publication decisions.

\section*{Acknowledgments and availability}
The author thanks the cited researchers and Lean/mathlib contributors; citation implies no endorsement. EQP AI supported prototype development and computation. The accompanying package contains editable sources, figure code, assessment, retained scientific and formal evidence, and 21 saved primary comparison full texts. The source/version/hash index identifies their exact editions and records sources that remain available only through the review's online reading record.

\begingroup\raggedright
\bibliographystyle{unsrtnat}
\bibliography{references}
\endgroup
\end{document}

%% file: model_and_scalar.tex
\section{Introduction}\label{sec:intro}
Can an ancillary fermionic state supply the spatial structure needed to prepare a Chern band and still be returned exactly? For a closed two-band target, the answer is obstructed by topology: a continuous Bloch unitary carries the global frame of an atomic occupied band to another global frame. A nonzero-Chern band has no such frame. Here the ancillary state is an extended resource with a fixed number of orbitals per cell, and the final target and catalyst must be uncorrelated. We ask which occupations and which spatial decay of the Gaussian operation allow this exact return.

The central result is a resource criterion together with a locality boundary. A single catalyst orbital suffices precisely when its occupation contains an open region with occupation one and another with occupation zero. The operation transfers the initially occupied and empty target directions into the catalyst in these separate regions. Between them it only changes phases, so a smooth mixed occupation is allowed there. Figure~\ref{fig:plateau-mechanism} displays this mechanism for a retained explicit construction. The resource need not have a discontinuous Fermi surface, but the two distinct plateaus cannot coexist in a quasianalytic occupation. A separate obstruction shows that quasianalytic control cannot make the conversion even with an arbitrary measurable catalyst having any fixed finite number of bands.

\paragraph{Relation to existing preparation tasks.}
Many-body catalysis is an established framework. Stephen, Nandkishore, and Zhang construct catalysts for transformations between symmetry-protected topological phases using symmetric finite-depth circuits~\cite{stephen2025}. Their return condition motivates the question here, while the present particle-number-conserving Chern-band task has a different allowed operation and a different locality threshold. Gong and Guaita classify Gaussian states and locality-preserving Gaussian operations under their symmetry and exponential-decay assumptions~\cite{gong2022}. The successful controls here have slower than exponential tails. Critical-fermion embezzlement instead concerns approximate bipartite extraction with its own return and locality requirements~\cite{vanluijk2025}. Bosonic Gaussian thermal catalysis also imposes a different operation class~\cite{yadin2022}.

The Chern obstruction for closed evolution is closely related to D'Alessio and Rigol's distinction between infinite translation-invariant dynamics and finite samples with boundaries~\cite{dalessio2015}. Polynomial-section and compactly supported Wannier obstructions were developed by Dubail and Read and by Read~\cite{dubail2015,read2017}. Goldstein's finite-range dissipative obstruction and exponentially local construction~\cite{goldstein2019}, and the frustration-free Hall-conductance result of Bachmann, Du, and Fraas~\cite{bachmann2026}, concern constraints on dissipative generators and frustration-free parent Hamiltonians, respectively. Adaptive Gaussian preparation with measurements and feedforward provides another route: Bhuiyan, Pan, and Jian construct exponentially local adaptive steering toward a specified state and give numerical evidence that finite-range truncations prepare ensembles of same-Chern trajectories~\cite{bhuiyan2026}. These are different operation and target conditions from the closed joint-return equation studied here, so their depth statements are not directly compared with our global-error compiler bound. Wang's mean-error bound for closed Chern preparation is a useful quantitative comparison: a topology-forced defect occupies a finite area once projector gradients are bounded~\cite{wang2026}. We first eliminate the unknown catalyst occupation and then quantify the resulting transfer conflict.

\paragraph{Results and reading guide.}
Section~\ref{sec:model} fixes the return equation and the distinct locality and error notions. Theorem~\ref{thm:plateaus} gives the scalar resource criterion. Theorem~\ref{thm:qa} treats finite-band quasianalytic obstructions, including rank changes; Corollary~\ref{cor:log-boundary} identifies the logarithmic boundary. Their mathematical inputs are the classical Denjoy--Carleman criterion, Ingham-type uniqueness~\cite{bhowmik2016}, and resolution in quasianalytic classes~\cite{bierstone2001}. Section~\ref{sec:accuracy} gives explicit error floors: scalar and isotropic results depend only on a numerical control budget, while matrix results retain transfer or factor conditioning. Section~\ref{sec:implementation} turns the constructive protocol into finite-size joint-state guarantees. Detailed proofs follow in the appendices; Section~\ref{sec:verification} states the accepted partial formal coverage. Table~\ref{tab:scope} records the hypotheses that distinguish these conclusions.

\section{Model, return condition, and locality}\label{sec:model}
Let $\T^2=(\R/2\pi\Z)^2$, with coordinates $k=(k_x,k_y)$ and normalized Haar measure $\dd\mu=\dd^2k/(2\pi)^2$. The target has $n$ orbitals and the catalyst has $m<\infty$ orbitals per unit cell. Thus a sample of $N$ cells has $mN$ catalyst modes: finite band number does not mean a size-independent ancillary Hilbert space. A translation-invariant, particle-number-conserving Gaussian operation acts on the normal covariance through a unitary Bloch matrix
\begin{equation}\label{eq:blockU}
U(k)=\begin{pmatrix}A(k)&B(k)\\ C(k)&D(k)\end{pmatrix}.
\end{equation}
Vector norms are Euclidean, unsubscripted matrix norms are their induced operator norms, and $\norm{\cdot}_F$ denotes the Frobenius norm. For continuous matrix or scalar symbols, $\norm{\cdot}_\infty$ is the torus supremum norm.
The catalyst covariance $F(k)$ is a measurable Hermitian positive contraction. The target covariances $P_{\rm in}(k)$ and $P(k)$ are orthogonal projectors of the same rank. Exact joint return means
\begin{equation}\label{eq:exact-return}
U(P_{\rm in}\oplus F)U^*=P\oplus F
\quad\text{almost everywhere on }\T^2.
\end{equation}
All positive constructions use gauge-invariant (particle-number-conserving) Gaussian input states. On an infinite lattice the covariance specifies a quasifree state on the fermionic observable algebra, and exact return means equality of those states. Density operators and trace distances below refer to finite periodic samples. For these states the normal covariance fixes the full Gaussian state, so this equation also fixes the output product structure. It is a necessary covariance equation for a non-Gaussian catalyst undergoing the same Gaussian control, but it is not sufficient to establish return of that catalyst's higher correlations. General paired Gaussian states require their anomalous covariance as well and are not included in the positive statements.

Most constructive and quantitative statements use two target orbitals and the atomic input $P_0=\diag(1,0)$. We use the first-Chern-number convention
\begin{equation}\label{eq:chern}
\Ch(P)=\frac{1}{2\pi i}\int_{\T^2}\tr(P\,\dd P\wedge\dd P).
\end{equation}
The integral in \eqref{eq:chern} uses the oriented area element, not normalized Haar measure. When $P$ is only continuous, its Chern class has the usual bundle meaning; the differential formula requires $C^2$ regularity. The quantitative target is always $C^2$ with $\Ch(P)\ne0$.

Approximate return is measured by the uniform joint covariance residual
\begin{equation}\label{eq:epsilon}
\begin{split}
\Delta_F&=U(P_0\oplus F)U^*-(P\oplus F),\\
\varepsilon&=\esssup_{k\in\T^2}\norm{\Delta_F(k)}_{\op}.
\end{split}
\end{equation}
Both matrices in the difference are positive contractions, so $0\le\varepsilon\le1$. The cross blocks are part of this error. Define also the mean covariance error
\begin{equation}\label{eq:mean-error}
\overline\varepsilon=\int_{\T^2}\norm{\Delta_F(k)}_{\op}\,\dd\mu(k).
\end{equation}
The finite-volume joint-state error is $\distT(\rho,\sigma)=\frac12\norm{\rho-\sigma}_1$. A one-mode occupation measurement gives a lower bound on the joint trace distance from a finite-system covariance defect: $\distT_{\rm joint}\ge\norm{\Delta}_{\op}$. The reverse direction needs additional norm or dimension information; finite-mode Gaussian continuity estimates illustrate this distinction~\cite{bittel2025}. Here global upper bounds come from the specific Gaussian protocol or its Fock-space unitary approximation, not from $\varepsilon$ alone. Appendix~\ref{app:quantitative} gives the stated mean-error and finite-sample lower bounds.

\paragraph{Locality conventions.}
Write $U(k)=\sum_{x\in\Z^2}\widehat U_x e^{ik\cdot x}$. An endpoint Fourier radius $R$ means that $\widehat U_x=0$ unless $|x_1|,|x_2|\le R$ and that the resulting matrix is unitary on the whole continuum torus. Exponential locality can instead be imposed by $\sum_x\norm{\widehat U_x}e^{a|x|}<\infty$. We also consider
\begin{equation}\label{eq:phi-profile}
\phi_\gamma(r)=\frac{r}{[\log(e+r)]^\gamma},\qquad
\norm{\widehat U_x}\le K_0e^{-a\phi_\gamma(|x|)}.
\end{equation}
Constants are fixed for the chosen resource, target, and regularity class before increasing system size or decreasing approximation error. A finite-time exponentially weighted quadratic evolution has an exponentially local endpoint; an arbitrary smooth endpoint need not have such a bound. A finite-range Hamiltonian generally produces an endpoint with nonzero tails, so its hopping range is not the endpoint radius $R$. A polar-normalized Fourier truncation also generally has infinite Fourier support. The constructive circuit depth in Section~\ref{sec:implementation} is a third quantity: that finite-size circuit may break translation symmetry.

All continuum statements keep a fixed finite unit cell. A fixed larger supercell can be treated on its reduced Brillouin torus, but arbitrary size-dependent finite-grid unitaries and endpoints without a fixed translation symmetry are outside the exact no-go theorem. An almost-everywhere representative must also be distinguished from its values on a particular finite momentum grid.

\section{The exact scalar resource}\label{sec:scalar}
\begin{theorem}[Two purity plateaus]\label{thm:plateaus}
Let the catalyst be scalar, $F=f:\T^2\to[0,1]$, and let $P_0=\diag(1,0)$. If a continuous $U:\T^2\to U(3)$ satisfies \eqref{eq:exact-return} with a continuous nonzero-Chern rank-one target, then there are nonempty open sets $O_+$ and $O_-$ on which $f=1$ and $f=0$, respectively, almost everywhere.

Conversely, these two plateau conditions suffice for exact conversion to every prescribed analytic rank-one two-band projector $P$ of any chosen Chern number. For every fixed Gevrey order $s>1$, the converter can be chosen in $SU(3)$ with Gevrey-$s$ regularity and realized in bounded time by a quadratic generator with uniformly stretched-exponential spatial tails.
\end{theorem}

\begin{proof}[Necessity]
Let $a=Ue_1$ and $b=Ue_2$, split into target and catalyst components. The exact intertwining relation gives
\begin{equation}\label{eq:scalar-eigen}
\begin{aligned}
Pa_S&=a_S,&(1-f)a_C&=0,\\
Pb_S&=0,&fb_C&=0.
\end{aligned}
\end{equation}
If $a_C$ vanished identically, $a_S$ would be a global normalized section of $\ran P$. If $b_C$ vanished identically, $b_S$ would frame its complementary line. Either would imply $\Ch(P)=0$. Thus each continuous catalyst component is nonzero on some open set, where \eqref{eq:scalar-eigen} forces the corresponding pure occupation. The target equations extend from a full-measure set by continuity.
\end{proof}

For a scalar catalyst, exact pure-target output already enforces joint return. If the target block of a positive contraction is a projector, positivity of the covariance and its complement forces the cross block to vanish. Momentum-wise trace conservation then fixes the remaining scalar entry to its input value, $f_{\rm out}=f$. For Gaussian inputs this is product-state return. This observation does not remove the joint-return assumption for matrix occupations or approximate preparation.

The construction uses two disks lying inside the plateaus. The filled transfer $a_C$ can be nonzero only where $f=1$, and the empty transfer $b_C$ only where $f=0$. Each transfer is needed because its target line cannot have a global nonvanishing section. In the occupied disk a smooth rotation exchanges the occupied and empty target directions through the catalyst and inserts an integer phase winding. In the empty disk a compensating rotation contracts the opposite phase winding while fixing the occupied target orbital. Outside the disks the converter is diagonal and preserves every scalar occupation, including mixed values. Flat joins make the operation smooth across the boundaries. Appendix~\ref{app:construction} gives the matrices, phase gluing, and matching to a prescribed analytic target.

An explicit resource is the ground-state occupation of a nearest-neighbor scalar metal,
\begin{equation}\label{eq:metal}
f(k)=\mathbf 1_{\{\xi(k)<0\}},\qquad
\xi(k)=4-2\cos k_x-2\cos k_y-r_F^2,
\end{equation}
with $0<r_F<2$ and a contractible filled pocket. The resource contains one orbital per cell, hence an extensive number of modes on a large sample. It is assumed available; its preparation cost is not included in the converter depth. A regular Fermi curve and a discontinuity in $f$ are not required by Theorem~\ref{thm:plateaus}. Smooth mixed functions with two pure plateaus also satisfy it.

\begin{figure*}[t]
\centering\includegraphics[width=0.94\textwidth]{plateau_mechanism.pdf}
\caption{How pure regions enable exact return. The retained buffered scalar construction is shown along $k_y=0$, with lattice radius $r=\sqrt{4-2\cos k_x-2\cos k_y}$. Left: the zero-temperature metal $f_0=\mathbf1_{\{r<0.6\}}$ and a smooth mixed plateau occupation both equal one on the occupied mixing region $r<0.4$ and zero on the empty mixing regions $0.8<r<1.8$. Right: the transfer probabilities $|Ce_1|^2$ and $|Ce_2|^2$ are supported in those separate pure regions. In the intervening buffer both vanish and the converter is diagonal, allowing mixed occupations without a return defect. The curves are direct evaluations of the retained construction, not optimized controls or numerical evidence for a general theorem. The target-matching operation leaves these transfer magnitudes unchanged.}\label{fig:plateau-mechanism}
\end{figure*}

The word ``purity'' here refers to eigenvalues exactly at zero and one on open sets. It does not mean merely an occupation gap around $1/2$. A finite-temperature occupation $f_\beta=(1+e^{\beta\xi})^{-1}$ has no pure plateau for finite $\beta$ and finite $\xi$, so it cannot perform the exact task. More quantitatively, if $0<f_{\min}\le f\le f_{\max}<1$, the same section argument gives
\begin{equation}\label{eq:fullrank}
\varepsilon\ge\max\{f_{\min},1-f_{\max}\}.
\end{equation}
For example, write $a=Ue_1$. Almost everywhere, the residual expectation obeys $\langle a,\Delta_f a\rangle\ge1-\norm{Pa_S}^2-f_{\max}|a_C|^2$. The right-hand side is continuous and is at least $1-f_{\max}$ at a topology-forced zero of $Pa_S$. Taking nearby points in the full-measure set yields the essential-supremum bound. The complementary section gives $f_{\min}$ in the same way. No value of a merely measurable $f$ is prescribed at the selected zero. A buffered low-temperature approximation and its global-state error are treated in Appendix~\ref{app:state-error}.

The scalar construction returns the catalyst Gaussian state exactly, and hence its density operator on any finite sample satisfying the sampled identity. For a mixed catalyst, this is a statement about its density operator. A diagonal phase can preserve $f$ while changing its correlations with an external reference. In the retained purification example those correlations acquire Chern number $-\Ch(P)$ per ideal use (Appendix~\ref{app:state-error}); the target is pure and remains decoupled. This gives a concrete account of what density-operator reuse preserves and what it does not. Likewise, the covariance obstruction extends to non-Gaussian catalysts, whereas scalar Gaussian sufficiency does not establish sufficiency for arbitrary states with the same $f$.

%% file: regularity_boundary.tex
\section{The finite-band regularity boundary}\label{sec:regularity}
Why do smooth mixed plateaus succeed while more rapidly decaying resources or controls fail? Quasianalyticity forbids a function from being exactly flat on an open region unless that constraint persists throughout the connected domain. The scalar obstruction uses this unique continuation for individual transfer entries. For a matrix-valued occupation, filled and empty transfers can enter different catalyst directions, so that argument does not suffice. Exact joint return nevertheless has a finite-dimensional reduction independent of the occupation's regularity. The proof has three steps: replace the active occupation by a projector; extend its generic values away from finitely many points; cancel its Chern-form contribution before taking the puncture limit. Only the last step uses the topology of the target.

\subsection{A pure active covariance determined by the converter}
\begin{proposition}[Exact pure reduction]\label{prop:pure-reduction}
At any momentum where \eqref{eq:exact-return} holds, define
\begin{equation}\label{eq:krylov}
\mathcal R=[CP_{\rm in},DCP_{\rm in},\ldots,D^{m-1}CP_{\rm in}].
\end{equation}
The orthogonal projector $Q$ onto $\ran\mathcal R$ satisfies
\begin{equation}\label{eq:pure-return}
U(P_{\rm in}\oplus Q)U^*=P\oplus Q.
\end{equation}
Furthermore, $F-Q\ge0$ is supported in a reducing unitary subspace of $D$ that does not couple to the target.
\end{proposition}
\begin{proof}
The lower-right block of the return equation is the affine fixed-point identity
\begin{equation}\label{eq:stein}
F=CP_{\rm in}C^*+DFD^*.
\end{equation}
The increasing partial sums
\begin{equation}\label{eq:minimum}
F_{\min}=\sum_{j\ge0}D^jCP_{\rm in}C^*(D^*)^j
\end{equation}
are bounded above by $F$. Their limit solves \eqref{eq:stein}. Put $H=F-F_{\min}\ge0$. Then $H=DHD^*$. Since $B^*B=I-D^*D$, taking a trace gives $\tr(BHB^*)=0$, hence $BH=0$. Subtracting its contribution from every output block shows that the same exact equation holds with $F_{\min}$.

If $F_{\min}$ had an eigenvalue $\lambda\in(0,1)$ with eigenspace $S$, spectral projection of that exact equation at $\lambda$ would give $U(0\oplus\Pi_S)U^*=0\oplus\Pi_S$. Thus $B|_S=0$ and $D|_S$ is unitary. A finite-dimensional invariant isometric subspace of a contraction is reducing. The relation $DD^*+CC^*=I$ then gives $C^*|_S=0$, so every summand in \eqref{eq:minimum} vanishes on $S$, a contradiction. Therefore $F_{\min}=Q$ is a projector. Positivity identifies its range with the span of all $D^jCP_{\rm in}$, and Cayley--Hamilton truncates that span at $m-1$. Finally, $H=DHD^*$ makes $\ran H$ invariant and onto under $D$, and $BH=0$ makes $D$ isometric there. Finite dimensionality and contraction make that subspace reducing; $DD^*+CC^*=I$ then gives $C^*|_{\ran H}=0$.
\end{proof}

Affine covariance maps and invariant-state sums are standard in Gaussian dynamics; Carlen gives a recent systematic treatment~\cite{carlen2026}. Proposition~\ref{prop:pure-reduction} uses the exact pure-target and joint-return conditions to make the minimal covariance a projector. It does not require a limit of $D^j$, and it does not describe a physical replacement of the supplied resource. In particular, it gives no continuity estimate $\norm{F-Q}\to0$ for approximate return.

\subsection{Admissible quasianalytic classes}
Let $\mathfrak m=(\mathfrak m_j)_{j\ge0}$ be positive and logarithmically convex, with $\mathfrak m_0=1$, and assume differentiation closure,
\begin{equation}\label{eq:dc-assumptions}
\sup_{j\ge1}\left(\frac{\mathfrak m_{j+1}}{\mathfrak m_j}\right)^{1/j}<\infty.
\end{equation}
We use the Roumieu class $C_{\mathfrak m}$ defined on compact coordinate sets by $|\partial^\alpha h|\le A B^{|\alpha|}|\alpha|!\mathfrak m_{|\alpha|}$ for some $A,B>0$. These assumptions supply the algebra, composition, coordinate division, differentiation, and inverse-function properties used below~\cite{bierstone2001}. The Denjoy--Carleman criterion is
\begin{equation}\label{eq:dc-sum}
\sum_{j\ge0}\frac{\mathfrak m_j}{(j+1)\mathfrak m_{j+1}}=\infty.
\end{equation}
When it holds, the class is quasianalytic: a vanishing Taylor series forces local vanishing.

\begin{theorem}[Two independent exact obstructions]\label{thm:qa}
Fix finite $n,m$ and suppose \eqref{eq:exact-return} holds. Then $\Ch(P)=\Ch(P_{\rm in})$ under either of the following sets of hypotheses:

\begin{enumerate}
\item $C_{\mathfrak m}$ satisfies \eqref{eq:dc-assumptions}--\eqref{eq:dc-sum}, $U,P_{\rm in}\in C_{\mathfrak m}$, $P\in C^2$, and $F$ is any measurable positive contraction.
\item $F\in C_{\mathfrak m}$ for such a quasianalytic class, and $U,P_{\rm in},P$ are globally $C^2$.
\end{enumerate}
\end{theorem}

These are independent hypotheses, not a demand that both $U$ and $F$ be quasianalytic. The proof addresses rank changes directly. A uniform catalyst purity gap, a global eigenframe of $F$, and a damping assumption are not required.

\begin{proof}
\emph{Projector extension.} For a finite matrix $H$ with entries in the quasianalytic class, the projector onto its generic kernel is a bounded quotient of class functions. Indeed, for $Z=H^*H$ of generic rank $q>0$ it equals
\begin{equation}\label{eq:kernel-formula}
\frac{Z^q-e_1(Z)Z^{q-1}+\cdots+(-1)^q e_q(Z)I}{(-1)^q e_q(Z)}
\end{equation}
on the maximal-rank set. Here $e_j$ are elementary symmetric polynomials; for $q=0$ the kernel projector is $I$.

Bierstone--Milman's principal-ideal resolution theorem~\cite[Theorem 5.9]{bierstone2001} makes the denominator locally a monomial times a nonvanishing factor after finitely many admissible blowups. Boundedness permits coordinate division of the numerator by the same monomial. On a compact real surface all nontrivial blowup centers are points; codimension-one blowups are identities. Consequently the quotient descends to a class function away from finitely many points. Appendix~\ref{app:regularity} gives this step in detail. The generic kernel or range projector therefore extends to a $C^2$ projector $\widetilde Q$ on $\T^2\setminus S$ for a finite $S$. No extension through $S$ is asserted.

\emph{Reduction of the return equation.} In the first case apply this statement to the range projector of \eqref{eq:krylov}. Proposition~\ref{prop:pure-reduction} and continuity give \eqref{eq:pure-return} throughout the punctured torus. In the second case apply it to $H=I-F$. Spectral projection of \eqref{eq:exact-return} at eigenvalue 1 gives the same identity for the generic eigenvalue-1 projector of $F$.

\emph{Cancellation and the puncture limit.} Set $R_0=P_{\rm in}\oplus\widetilde Q$ and $R_1=UR_0U^*=P\oplus\widetilde Q$. On the punctured torus the difference of the first Chern forms is
\begin{equation}\label{eq:transgression}
\begin{split}
c_1(P)-c_1(P_{\rm in})&=\dd\alpha,\\
\alpha&=\frac{1}{2\pi i}\tr(R_0U^*\dd U).
\end{split}
\end{equation}
The catalyst term cancels before integration. Since $\norm{\widetilde Q}\le1$ and $U$ has a globally bounded derivative, $\alpha$ is bounded even if derivatives of $\widetilde Q$ diverge. Remove disks of radius $\rho$ around $S$. Stokes' theorem bounds the integral by a constant times the total boundary length, which tends to zero with $\rho$. The target Chern forms are globally bounded, so restoring the disks proves the assertion.
\end{proof}

This argument also proves that a pure catalyst projector smooth except at finitely many point nodes cannot change the target Chern number under globally $C^2$ control. A curve singularity is different because the boundary of a thin neighborhood need not have vanishing length. The theorem does not claim that every singular curve is a sufficient resource.

\subsection{Constructive sharpness and the logarithmic scale}
If the series in \eqref{eq:dc-sum} converges, compactly supported class cutoffs exist. Replacing the cutoffs in the scalar construction by these functions gives exact conversion in $C_{\mathfrak m}$, together with a bounded-time generator in the same class. One may simultaneously choose a smooth mixed scalar occupation with the required plateaus. The result is existential over suitable resources, rather than a classification of all allowed matrix occupations.

\begin{corollary}[Logarithmic locality boundary]\label{cor:log-boundary}
Start from the atomic input $P_0$. For the profile \eqref{eq:phi-profile}, exact conversion to a $C^2$ nonzero-Chern target is impossible with any fixed finite number of catalyst bands if $0\le\gamma\le1$ and the converter satisfies that profile. Independently, a finite-band catalyst covariance with that profile cannot enable conversion under globally $C^2$ control. For every fixed $\gamma>1$, a scalar Gaussian catalyst and a converter and bounded-time generator with that profile exist for any prescribed analytic two-band Chern target.
\end{corollary}
To see this, take $\mathfrak m_j=[\log(e+j)]^{\gamma j}$. The series \eqref{eq:dc-sum} has the same convergence behavior as $\sum_j[j(\log j)^\gamma]^{-1}$. The derivative class and the Fourier envelope agree up to fixed positive constants, as verified in Appendix~\ref{app:regularity}. The scalar open-set uniqueness is also a direct consequence of Bhowmik, Ray, and Sen~\cite[Theorem 2.7]{bhowmik2016} for $\gamma>0$; $\gamma=0$ is the real-analytic case. The numerical threshold is classical analysis; its role here is to separate the two catalytic possibilities.

At fixed dimensions, fixed atomic input $P_0$ and nonzero-Chern target $P$, and fixed numerical converter constants on the quasianalytic side, a compactness argument gives a positive infimum of the mean covariance error $\overline\varepsilon$ over all measurable $F$. Uniform Fourier compactness and weak-* compactness of $F$ would otherwise produce an exact forbidden converter. This assertion is qualitative for arbitrary matrix occupations: it supplies no explicit budget-only modulus. A bound on $F$ alone, with unrestricted control, does not provide the converter compactness needed by this argument.

\begin{table*}[t]
\centering\small
\begin{tabularx}{\textwidth}{@{}p{0.19\textwidth}p{0.37\textwidth}X@{}}
\toprule
Question & Material hypotheses & Retained conclusion \\
\midrule
Exact scalar resource & Atomic two-band input; continuous converter; continuous nonzero-Chern target & Occupied and empty open plateaus are necessary. They suffice for any prescribed analytic target with a suitable Gevrey converter. \\
Exact finite-band obstruction & Quasianalytic $U,P_{\rm in}$ and measurable $F$; or independently quasianalytic $F$ and globally $C^2$ projectors and control & The target Chern number is preserved. No uniform catalyst purity gap or global occupation eigenframe is assumed. \\
Logarithmic locality & Fixed finite cell; atomic input; Fourier profile $e^{-ar/\log^\gamma(e+r)}$ & Exact conversion is forbidden for $0\le\gamma\le1$; suitable scalar resources, converters and generators exist for every fixed $\gamma>1$. \\
Approximate scalar/isotropic return & Specified endpoint range or numerical derivative budget & Explicit positive joint-covariance error floor, without a damping assumption on $D$. \\
Approximate two-band matrix return & Arbitrary measurable $F$; positive attained transfer minimum, or certified factor data and reduced-transfer minimum & Explicit conditioned floor. Fixed compact budgets also give qualitative positivity; the explicit original-budget-only modulus remains unresolved. \\
\bottomrule
\end{tabularx}
\caption{Scope of the main results. Positive state-return statements use gauge-invariant Gaussian inputs. Covariance lower bounds also constrain non-Gaussian catalysts under the same Gaussian operation. The table summarizes the theorems; it does not enlarge their hypotheses or formal coverage.}\label{tab:scope}
\end{table*}

%% file: approximation.tex
\section{Explicit bounds for approximate return}\label{sec:accuracy}
The exact obstruction yields positive fixed-budget error floors by compactness, but does not quantify them. In the explicit scalar bounds the occupation $f$ and its derivatives are not supplied data. For matrix occupations, the quantitative hypotheses will additionally include measured or certified transfer data. The useful quantitative reduction is to eliminate the unknown occupation before estimating functions of the converter. This also avoids restricting an almost-everywhere statement about a measurable occupation to a specially selected curve.

\subsection{Scalar and isotropic occupations}
Suppose $F=fI_m$ and the target has two orbitals. Put $c_{\rm iso}=1$ for $m=1$ and $c_{\rm iso}=2$ for the stated isotropic extension with $m>1$. There are scalar functions $a,b$, obtained from constant matrix elements of the lower-left block $C$, such that
\begin{equation}\label{eq:twopeaks}
\norm a_\infty,\norm b_\infty\ge\sqrt{1-\varepsilon^2},
\qquad \norm{ab}_\infty\le c_{\rm iso}\varepsilon.
\end{equation}
For the two peaks, the sections $PAe_1$ and $(I-P)Ae_2$ must each vanish somewhere. The target part of the residual intertwining equation gives
\begin{equation}\label{eq:wrongsectors}
\norm{(I-P)Ae_1}\le\varepsilon,\qquad
\norm{PAe_2}\le\varepsilon.
\end{equation}
Unitarity then forces a catalyst transfer of norm at least $\sqrt{1-\varepsilon^2}$ at each respective zero. Fix constant catalyst directions attaining these peaks to define $a,b$.

For $m=1$ the lower row of the intertwining residual is $((1-f)a,-fb)$, so
\begin{equation}\label{eq:scalar-minimize}
(1-f)^2|a|^2+f^2|b|^2\le\varepsilon^2.
\end{equation}
Minimizing in $f\in[0,1]$ and using $|a|^2+|b|^2\le1$ gives $|ab|\le\varepsilon$. The zero-denominator case is immediate. For $m>1$, the two separate column bounds give $|ab|\le\varepsilon(|a|+|b|)\le2\varepsilon$. Once $f$ has disappeared, continuity extends the product bound to every momentum.

Define
\begin{equation}\label{eq:root-function}
\mathfrak r(t)=\frac{2t}{1+\sqrt{1+4t^2}},\qquad t\ge0.
\end{equation}
It is the nonnegative solution of $x=t(1-x^2)$.

\begin{theorem}[Finite endpoint range]\label{thm:scalar-range}
Let $P_0=\diag(1,0)$ and let $P\in C^2(\T^2)$ be a rank-one two-band projector with $\Ch(P)\ne0$. If $U$ is unitary on $\T^2$ and has Fourier radius $R$, then for any measurable scalar or isotropic occupation,
\begin{equation}\label{eq:scalar-range}
c_{\rm iso}\varepsilon\ge2^{-8R}(1-\varepsilon^2),\qquad
\varepsilon\ge\mathfrak r(2^{-8R}/c_{\rm iso}).
\end{equation}
\end{theorem}
\begin{proof}
For a two-variable polynomial $p$ of coordinate degrees $d_x,d_y$, the classical Mahler measure estimate is
\begin{equation}\label{eq:mahler}
\norm p_\infty\le2^{d_x+d_y}M(p).
\end{equation}
The one-variable version follows by writing $p$ as a product of root factors and using $|z-\alpha|\le2\max\{1,|\alpha|\}$ on $|z|=1$. Apply its logarithmic form successively in both variables. Multiplicativity and $M(p)\le\norm p_\infty$ yield, for radius-$R$ Laurent polynomials,
\begin{equation}\label{eq:product-bound}
\norm{ab}_\infty\ge2^{-8R}\norm a_\infty\norm b_\infty.
\end{equation}
Multiplication by monomials removes negative powers without changing torus norms. Combining \eqref{eq:product-bound} with \eqref{eq:twopeaks} proves the result.
\end{proof}

Equivalently, a desired $0<\varepsilon<1$ requires
\begin{equation}\label{eq:range-cost}
R\ge\frac1{8\log2}\left[\log\frac{1-\varepsilon^2}{c_{\rm iso}\varepsilon}\right]_+.
\end{equation}
Here $[x]_+=\max\{x,0\}$; integer radii obey the corresponding ceiling. This is an algebraic restatement of the bound, not an optimality claim. The constant is conservative. For one catalyst band and $R=1$, it gives $\varepsilon\ge\mathfrak r(1/256)\simeq0.00390619$. This is a lower bound on the endpoint Fourier radius of the fixed-cell task; it is not a matching lower bound on the translation-breaking circuit approximations in Section~\ref{sec:implementation}.

If the particular transfer functions admit radius-$R$ Laurent approximants within uniform error $\eta$, the same argument gives
\begin{equation}\label{eq:near-range}
c_{\rm iso}\varepsilon+2\eta+\eta^2
\ge2^{-8R}\bigl[\sqrt{1-\varepsilon^2}-\eta\bigr]_+^2.
\end{equation}
The approximants need not be unitary. A certified tail bound is needed to use \eqref{eq:near-range}; an unverified Fourier plot is insufficient.

\begin{figure*}[t]
\centering\includegraphics[width=0.94\textwidth]{error_floors.pdf}
\caption{Two different finite-range certificates. Left: the scalar and isotropic lower bounds $\mathfrak r(2^{-8R}/c_{\rm iso})$. Right: the arbitrary two-band bound $b_*^2/(64\,2^{16R})$, evaluated at supplied $b_*=\max\{b_+,b_-\}$. The matrix bound loses strength as the transfer minimum decreases and gives zero when $b_*=0$. Both panels evaluate conservative analytic formulas at integer endpoint radii; they do not show achievable errors, certify the plotted conditioning data for a particular converter, or compare circuit-depth scaling. The difference between the panels is the extra input required for the matrix certificate.}\label{fig:finite-range-floor}
\end{figure*}
\subsection{A numerical quasianalytic budget}
The same transfer conflict can be combined with the Remez inequality of Nazarov, Sodin, and Volberg~\cite[Theorem B]{nsv2004}. Let $M_0=1$, let $(M_j)$ be positive and logarithmically convex, and write $\mathcal A(j)=M_j/M_{j-1}$. Extend these ratios to a positive nondecreasing $C^1$ or piecewise-linear function. Suppose every shortest lifted torus segment $k(t)=k_0+tv$, $t\in[0,1]$, $|v_i|\le\pi$, obeys
\begin{equation}\label{eq:derivativebudget}
\norm{\frac{\dd^j}{\dd t^j}U(k(t))}_{\op}
\le H M_j,\qquad H\ge e.
\end{equation}
A finite sum of reciprocal derivative ratios defines a stopping index $N_*$ and an explicit constant $q_*>0$; the complete recipe is \eqref{eq:bangbudget} in Appendix~\ref{app:quantitative}. Thus the next theorem is a numerical certificate once $H$ and the derivative sequence have been bounded, not merely a statement that $U$ is smooth.

\begin{theorem}[Derivative-budget floor]\label{thm:qa-budget}
For the same atomic input and $C^2$ nonzero-Chern rank-one target, suppose \eqref{eq:derivativebudget} holds and the index $N_*$ in \eqref{eq:bangbudget} is finite. Scalar or isotropic joint return then satisfies
\begin{equation}\label{eq:qa-floor}
\varepsilon\ge\mathfrak r(q_*/c_{\rm iso}).
\end{equation}
\end{theorem}
Appendix~\ref{app:quantitative} proves this by joining the two transfer peaks, taking real projections with constant phases, and applying the cited Remez inequality to a set of length at least $1/2$. Only the derivative data through order $2N_*$ enter. The normalization $H\ge e$ prevents a zero Bang degree from invalidating this application.

For example, choose $\mathcal A(s)=\kappa s[\log(e+s)]^\gamma$, with $0\le\gamma\le1$. The sum in \eqref{eq:bangbudget} diverges, $g_*\le1+\gamma$, and one can take
\begin{equation}\label{eq:log-budget}
q_*=[8e^{5+\gamma}]^{-4N_*}.
\end{equation}
This gives an explicit positive floor through $\gamma=1$. It can be very small and its finite index can be very large. For a Wiener budget $\sum_x\norm{\widehat U_x}e^{a|x|}\le B$, use $H=\max\{e,B\}$ and $\kappa=\pi\sqrt2/a$ with $\gamma=0$. A pointwise coefficient envelope is converted to a Wiener budget at a smaller exponent, not at the unchanged exponent. The moment recipe in Appendix~\ref{app:quantitative} handles the full logarithmic envelope directly.

\subsection{Arbitrary two-band occupations}
For $m=2$, let $F$ be any measurable $2\times2$ positive contraction, without an eigenframe or purity-gap assumption. Write
\begin{equation}\label{eq:transfer-minima}
v=Ce_1,\quad w=Ce_2,\quad
b_+=\min_{\T^2}\norm v,\quad b_-=\min_{\T^2}\norm w.
\end{equation}
For a radius-$R$ converter, the retained bound is
\begin{equation}\label{eq:matrix-floor}
\varepsilon\ge\frac{\max\{b_+^2,b_-^2\}}{64\,2^{16R}}.
\end{equation}
It follows from the determinant estimates
\begin{equation}\label{eq:minor-products}
|\det(v,Dv)|\norm w\le5\varepsilon,\qquad
|\det(v,D^*v)|\norm w\le5\varepsilon,
\end{equation}
together with their complementary versions. A normalized transfer projector is globally defined when the corresponding minimum is positive. Appendix~\ref{app:factor} gives the proof, including an output-effect estimate that remains valid in the presence of dark modes, meaning catalyst directions invisible in the target output. If both $b_+$ and $b_-$ vanish, even at different momenta, \eqref{eq:matrix-floor} gives zero.

One can also handle common zero curves without dividing through them. Suppose a supplied Laurent factorization approximates the physical transfer block:
\begin{equation}\label{eq:factor-data-main}
\begin{gathered}
\norm{C-g\widetilde C}_\infty\le\eta\le\tfrac18,
\qquad \norm g_\infty=1,\\
\norm{\widetilde C e_1}^2+\norm{\widetilde C e_2}^2\ge b^2>0.
\end{gathered}
\end{equation}
Let the coordinate half-widths of $U,g,\widetilde C$ be $(r_x,r_y)$, $(s_x,s_y)$, and $(t_x,t_y)$, respectively, and set
\begin{equation}\label{eq:factor-exponent-main}
E_{\deg}=6(s_x+s_y+t_x+t_y)+2(r_x+r_y).
\end{equation}
Theorem~\ref{thm:factor} proves
\begin{equation}\label{eq:factor-floor-main}
\varepsilon+\eta\ge\frac{b^2}{200\,2^{E_{\deg}}}.
\end{equation}
No positive lower bound on $|g|$ is required, and no exactly unitary reference converter is introduced. The factors, their normalization and degrees, and the reduced-transfer lower bound are substantive supplied data. The theorem remains conditioned on them.

The occupation-free algebra explains why the factor zeros cause no division problem. With $\widetilde v=\widetilde C e_1$, $\widetilde w=\widetilde C e_2$, and $e_*=\varepsilon+\eta$, it gives
\begin{equation}\label{eq:weighted-main}
\begin{aligned}
|g|^2|\widetilde v^*\widetilde w|&\le\tfrac94 e_*,\\
|g|^3|\det(\widetilde v,D\widetilde v)|\norm{\widetilde w}&\le7e_*.
\end{aligned}
\end{equation}
The second estimate also holds with $D^*$ and with the two transfers exchanged. Laurent-polynomial propagation removes the scalar weight at a degree cost. A globally gapped top-eigenvalue projector of $\widetilde v\widetilde v^*-\widetilde w\widetilde w^*$ then replaces the singular physical transfer direction. Norm-close projector bundles would cancel the catalyst contribution and force $\Ch(P)=0$, yielding \eqref{eq:factor-floor-main}.

The scalar product estimate cannot be extended to matrices by replacing scalar transfers with their norms. For the target--catalyst SWAP, $P=P_0=F=\diag(1,0)$ gives exact return with both transfer norms equal to one. This is a control with zero Chern change that defeats a proposed algebraic reduction; it is not a counterexample to the topological theorems. The determinant route respects this distinction.

%% file: implementation_and_discussion.tex
\section{Finite-size implementation and resource accounting}\label{sec:implementation}
The positive construction has a bounded-time generator with almost exponential tails. It also admits an approximate nearest-neighbor implementation on a finite periodic lattice. The bound concerns a supplied catalyst and ideal native fermionic Gaussian gates.

\begin{proposition}[Global-error compilation]\label{prop:compilation}
Fix a plateau resource, an analytic two-band target, and $\gamma>1$ in Corollary~\ref{cor:log-boundary}. On a torus of $N=L^2$ cells, choose the sampled representative so that the exact covariance identity holds at the sampled momenta. For $0<\delta<1$, the constructed ideal operation has a nearest-neighbor number-conserving Gaussian circuit approximation with joint target--catalyst trace-distance error at most $\delta$ and
\begin{equation}\label{eq:compiler}
\begin{aligned}
\mathrm{depth}&=O\!\left(\chi^2[\log(e+\chi)]^{2\gamma}\right),\\
\mathrm{gates}&=O\!\left(N\chi^2[\log(e+\chi)]^{2\gamma}\right),\\
\chi&=\log(C_0N/\delta).
\end{aligned}
\end{equation}
For a fixed Gevrey order $s>1$, the corresponding bounds are $O(\chi^{2s})$ and $O(N\chi^{2s})$.
\end{proposition}

The constants depend on the fixed construction, the target, plateau sizes, and regularity parameter; they are not uniform as $\gamma\downarrow1$. Appendix~\ref{app:compilation} supplies the retained patch factorization and error estimates. The method follows the local-evolution decomposition strategy of Haah, Hastings, Kothari, and Low~\cite{hhkl2020}, with Gaussian block synthesis by adjacent two-mode rotations. Linear-depth unitary meshes are established technology~\cite{clements2016}. A block of diameter $q$ contains $O(q^2)$ modes and has depth $O(q^2)$; a Fock-space norm bound converts the one-particle approximation into a global joint-state guarantee. The circuit need not have a translation-invariant endpoint, so the endpoint-range lower bounds are not claimed to match \eqref{eq:compiler}.

The depth excludes preparing the extensive catalyst, finding target-matching data with a uniform classical complexity bound, discretizing gate angles into a finite gate alphabet, and implementing fault tolerance. The operation is particle-number conserving but need not conserve the uncoupled Hamiltonian energy. A returned resource is not a work-free resource.

\paragraph{Finite temperature and reuse.}
For a buffered metal construction, catalyst mixing is kept a fixed energy distance $\Delta>0$ from the Fermi level. Replacing the plateau occupation by a genuine Gibbs occupation gives the sufficient finite-volume bound
\begin{equation}\label{eq:thermal-main}
\distT_{\rm joint}\le\delta_{\rm circ}+Ne^{-\beta\Delta},
\end{equation}
where $\distT(\rho,\sigma)=\frac12\norm{\rho-\sigma}_1$. The retained explicit geometry gives $\Delta=0.20$ in its chosen hopping units. Thus $\beta\ge\Delta^{-1}\log(2N/\delta)$ and $\delta_{\rm circ}\le\delta/2$ suffice. At fixed finite temperature, the global error of this fixed protocol tends to one as $N\to\infty$; this distinguishes accuracy of local observables from accuracy of the complete many-body state. The logarithmic inverse-temperature condition above is sufficient for this buffered protocol, not an optimal lower bound over all catalysts and converters.

Exact ideal reuse preserves the same catalyst. For $M$ approximate uses, contractivity and a telescoping comparison with the ideal product history give
\begin{equation}\label{eq:reuse-main}
\distT_{\rm history}\le M(\delta_{\rm circ}+Ne^{-\beta\Delta}).
\end{equation}
This estimate allows correlations left by earlier imperfect uses. It does not assume a fresh reset, and it does not establish indefinite noisy reuse. Appendix~\ref{app:state-error} gives the exact momentum-sector error representation behind these bounds. These reuse estimates assume each fresh target has the stipulated atomic input. Robustness to an unknown input perturbation is a separate catalytic question~\cite{son2026}; it is not established by ideal repeatability or by this accumulated-error bound.

\section{Discussion and open quantitative problem}\label{sec:discussion}
The main exact conclusion is a regularity boundary for a fixed-cell Gaussian return task. A one-band resource with occupied and empty plateaus is sufficient; arbitrary finitely many bands do not evade the quasianalytic obstruction. This result is compatible with the operational Gaussian classification of Gong and Guaita because the successful converter and resource leave the exponential-locality assumptions of that classification. It is also compatible with phase catalysts for SPT states and with dissipative Chern preparation, whose allowed operations and return requirements differ.

The quantitative conclusion is more restricted. Scalar and isotropic occupations have explicit floors at fixed finite range and at numerical quasianalytic budgets without a damping assumption on $D$. Arbitrary matrix occupations have a qualitative compact-budget floor, but the explicit two-band formulas retain transfer or factor conditioning. The unresolved problem is an explicit coefficient-uniform modulus using only the original converter budget across every common-zero, primitive-factor, and near-factor degeneration. Removing a common polynomial factor alone does not bound the minimum of the reduced transfer. The retained fixed-degree controls demonstrate this conditioning issue.

Several supporting branches are useful without enlarging the main claim. The source package preserves a finite-active-memory inequality under smooth reducing-bundle assumptions, a controlled-global-frame extension to several nonisotropic occupation bands, geometric excision estimates when transfer zeros are isolated by supplied holes, and exact fixed-converter certificates. These are summarized with their hypotheses in the deferred-findings note. In particular, the certified fixed-converter interval $0.770\le E_*<0.863$ and the factor-family minimax controls are high-error calibration examples; they do not demonstrate an efficient small-error matrix catalyst.

The mechanism and its limitations fit together. The scalar plateau construction removes the need for a Fermi-surface discontinuity, but it retains exact local purity in momentum space and nonquasianalytic control. For a mixed resource, returning the catalyst marginal also permits its correlations with an external purification to change. The matrix case shows why a one-dimensional transfer picture is insufficient: direction-sensitive data replace the scalar product bound, and zeros make conditioning part of the theorem.

The generic-projector extension and bounded transgression have analytic proofs in Appendix~\ref{app:regularity}; they are the main priority for specialist mathematical assessment because they carry the finite-band conclusion. The robust factor theorem has a separate analytic proof in Appendix~\ref{app:factor}. Their status as written arguments is distinct from their absence as complete endpoints of the accepted Lean supplement.

No statement here establishes a resource classification for all matrix-valued occupations, interacting or pairing controls, arbitrary non-Gaussian positive constructions, return of an arbitrary external purification, infinitely many orbitals per cell, or a universal finite-grid theorem without a common continuum extension. These distinctions identify the physical task to which the results apply.

%% file: verification.tex
\section{Scope of formal verification}\label{sec:verification}
The accompanying Lean~4 supplement verifies selected finite-dimensional and
Laurent-polynomial steps. Its physical two-band endpoint proves the bound
\[
 \varepsilon\ge
 \frac{\max\{b_+^2,b_-^2\}}{64\,2^{16R}}
\]
for the actual transfer minima, original Fourier radius, and an
almost-everywhere joint covariance bound. It assumes that the target and its
complement admit no continuous nowhere-zero section; the Chern implication
remains analytic. If both minima vanish, the bound is zero.

The supplement also verifies the robust factor-weighted estimates
\[
 |g|^2|\widetilde v^*\widetilde w|\le\tfrac94(\varepsilon+\eta)
\]
and the four forward/adjoint minor-product inequalities with coefficient
$7(\varepsilon+\eta)$. They use the actual converter, permit zeros of $g$,
and require no smooth occupation eigenframe or replacement unitary. Only the
occupation-free continuous products are extended from almost everywhere to
everywhere; the occupation-dependent intermediate bounds retain their
almost-everywhere quantifier.

The complete factor-conditioned error floor, exact three-factor propagation
at its stated Fourier exponent, reduced global projector and Chern-class
comparison, common-zero excision, and finite-grid state corollary have written
arguments but are not proved as complete results in the supplied Lean
supplement. The exact locality classification and positive physical
construction and compilation likewise retain analytic proofs. The unresolved research question is an explicit coefficient-uniform modulus
using only the original converter budget. Qualitative compact-budget
positivity is already established; it is distinct from these formalization gaps.

The supplied acceptance records cover 50 saved source files: 37 mathematical modules and 13 declaration-free audit wrappers. The prior 48 and later 2 are counted once; this is not a new joined cold acceptance of all 50. The saved accepted runs used only Lean's standard foundational axioms. Detailed declaration counts, source bindings, and logs are provided in \texttt{verification/VERIFICATION\_SCOPE.md}; they quantify the saved evidence, not theorem completeness. No new Lean compiler execution or expanded formal acceptance is claimed in this revision.

The retained check receipts record replays of the two-patch, purification,
and factor-removal examples, with consistent residuals and sampled Chern
values. No scientific replay was performed for this local publication export. Such
diagnostics~\cite{fukui2005} add no theorem or formal acceptance. Sources and
receipts are supplied.

%% file: construction_appendix.tex
\section{The scalar construction and its regularity}\label{app:construction}
This appendix supplies the constructive direction of the scalar criterion. Its two patches lie strictly inside the occupied and empty plateaus. In particular, the construction imposes no regularity on the occupation away from those patches.

\subsection{Two opposite vortices}
Choose centers $z_+$ and $z_-$ in disjoint disks contained in the two plateaus. By choosing the coordinate cuts away from both centers and shrinking the disks, their union and a thin connecting neighborhood fit in one flat rectangular chart of the torus. Write its complex coordinate as $z$. For a nonzero integer $q_0$, define away from the centers
\begin{equation}\label{eq:app-vortices}
 \phi_0(z)=\left(\frac{z-z_+}{|z-z_+|}\right)^{q_0}
 \left(\frac{\overline{z-z_-}}{|z-z_-|}\right)^{q_0}.
\end{equation}
The windings at the two centers are $q_0$ and $-q_0$. On an annular collar surrounding both disks, the total winding is zero. Hence $\phi_0=e^{i\theta}$ there for a single-valued real-analytic $\theta$. Choose a flat cutoff $\chi$ equal to one near the collar's inner boundary and zero near its outer boundary. Replace $\phi_0$ by $e^{i\chi\theta}$ in this collar, retaining $\phi_0$ inside and setting $\phi=1$ outside the chart neighborhood. An elongated outer collar can be used if necessary. The resulting phase is smooth away from the two centers, with no additional gauge singularities.

Fix a Gevrey order $s>1$. The cutoff and all bumps below can be chosen in $G^s$. On the occupied disk let $r=|z-z_+|$, choose a nonnegative radial bump $\eta$ positive inside and flat at its boundary, and put
\begin{equation}\label{eq:app-csb}
 c=\frac{r^{|q_0|}}{\sqrt{r^{2|q_0|}+\eta^2}},\qquad
 s_+=\frac{\eta}{\sqrt{r^{2|q_0|}+\eta^2}},\qquad b=c\phi.
\end{equation}
Here $s_+$ is an amplitude, distinct from the Gevrey order. Define
\begin{equation}\label{eq:app-filled-patch}
 U_+=\begin{pmatrix}
 |b|^2&-s_+&-s_+\overline b\\
 s_+b&b&-s_+^2\\
 s_+&0&\overline b
 \end{pmatrix},\qquad
 q=\binom{-s_+}{b},\quad P=I_2-qq^*.
\end{equation}
The relation $|b|^2+s_+^2=1$ proves column orthonormality and $\det U_+=1$. The unoccupied column is $(q,0)^\mathsf T$, so
\begin{equation}
 U_+(P_0\oplus1)U_+^*=P\oplus1.
\end{equation}
At the center, $r^{|q_0|}$ cancels the local vortex into a polynomial in $z-z_+$ or its conjugate, multiplied by the nonsingular phase from the other center. The denominator in \eqref{eq:app-csb} is strictly positive, while $s_+$ and $|b|^2$ are smooth functions of $r^2$. All entries therefore extend smoothly through the center.

On the empty disk choose the analogous amplitudes $c_-,s_-$ and $b_-=c_-\phi$, and set
\begin{equation}\label{eq:app-empty-patch}
 U_-=1\oplus\begin{pmatrix}b_-&s_-\\-s_-&\overline b_-\end{pmatrix},
 \qquad P=P_0.
\end{equation}
The opposite vortex is canceled in the same way. This matrix fixes the occupied target orbital and gives
$U_-(P_0\oplus0)U_-^*=P_0\oplus0$.
Outside both disks use
\begin{equation}
 U=\operatorname{diag}(1,\phi,\overline\phi),\qquad P=P_0.
\end{equation}
Flat boundary joins match these formulas to every derivative. The diagonal outside piece commutes with $P_0\oplus f$ for every scalar $f$. Thus they define an exact global returned-catalyst converter. The complementary target line has clutching winding $q_0$ on the occupied patch, so $\Ch(P)=-q_0$ with the stated orientation. Taking $q_0=-C$ realizes any nonzero desired integer $C$; $C=0$ requires no vortex.

\subsection{Matching a prescribed target}
Let $P_*$ be a prescribed analytic rank-one target with the same Chern number as the constructed $P$. Complex line bundles over the two-torus are classified by their first Chern class. Applying this to the occupied and complementary lines gives a smooth $W_0:\T^2\to U(2)$ with $W_0PW_0^*=P_*$. To retain the desired regularity, approximate $W_0$ uniformly by the polar part $W_1$ of a trigonometric-polynomial matrix. Choose the approximation so that $P'=W_1PW_1^*$ satisfies $\norm{P'-P_*}_\infty<1$. The matrix
\begin{equation}
 Z=P_*P'+(I-P_*)(I-P'),\quad Z^* Z=I-(P'-P_*)^2
\end{equation}
is invertible. Its polar factor $K$ obeys $KP'K^*=P_*$. This is the standard close-projector unitary~\cite[Section 5, Theorem 5.1]{simon2018kato}. Products, positive inverses and analytic functional calculus preserve the Gevrey class, so $W=KW_1$ is an exact $G^s$ matching map. Multiplying the constructed converter on the left by
$\operatorname{diag}(W,\det(W)^{-1})$ preserves its scalar catalyst covariance and restores determinant one.

This proves existence for each fixed target. It does not provide a uniform efficient classical algorithm for finding the bundle isomorphism for an arbitrary input description, nor bounds independent of the target or the plateau geometry.

\subsection{Cutoffs, the nonquasianalytic case, and a generator}
An explicit Gevrey bump in a disk of radius $a$ is
\begin{equation}
 \eta(r)=\begin{cases}
 \exp\!\left[1-\left(\dfrac{a^2}{a^2-r^2}\right)^{1/(s-1)}\right],&r<a,\\
 0,&r\ge a.
 \end{cases}
\end{equation}
The usual Cauchy-estimate optimization for
$e^{-t^{-1/(s-1)}}$ gives derivative bounds $AB^j(j!)^s$.
The same patch argument works in the admissible nonquasianalytic Denjoy--Carleman classes used in the main text. For completeness, write $M_j=j!\mathfrak m_j$. When
$\sum_j M_{j-1}/M_j<\infty$, choose widths
$a_j=cM_{j-1}/M_j$. The infinite convolution of the normalized uniform densities on $[-a_j/2,a_j/2]$ has compact support. Differentiating $j$ distinct factors gives
\begin{equation}
 \norm{\beta^{(j)}}_\infty
 \le\frac{2^j}{a_1\cdots a_j a_{j+1}}
 =\frac1c\left(\frac2c\right)^j M_{j+1}
 \le A B^jM_j.
\end{equation}
The final inequality is differentiation closure. Integrating this bump supplies flat steps. Products, coordinate changes, positive inverses and analytic functional calculus are among the stated class properties, so the patching and target matching remain in the class. A scalar occupation with both pure plateaus can also be chosen in it, for example $f=\cos^2\vartheta$ with $\vartheta$ constant at $0$ and $\pi/2$ on the two disks.

Every map $\T^2\to SU(3)$ is null-homotopic because $\pi_1(SU(3))=\pi_2(SU(3))=0$. Begin with a smooth homotopy having endpoint collars. Approximate it uniformly by polynomials in time and trigonometric polynomials in momentum, and restore its exact endpoints with class cutoffs in the collars. Polar normalization, followed by the determinant correction using the analytic cube root near one, restores an $SU(3)$ homotopy $U_t$ without changing the endpoints. Its generator
\begin{equation}
 h_t=i(\partial_tU_t)U_t^*
\end{equation}
is Hermitian, belongs to the same differentiation-closed class, and generates $U_t$ on a fixed time interval. Gevrey regularity gives uniformly
$\norm{\widehat h_t(x)}\le C e^{-a|x|^{1/s}}$; decreasing $a$ yields a weighted summability bound. In the logarithmic class, the corresponding profile is $e^{-a|x|/\log^\gamma(e+|x|)}$ for each fixed $\gamma>1$. Constants may deteriorate with small plateaus, complicated targets, or approach to the quasianalytic boundary.

For a mixed Gaussian catalyst, the resulting statement is exact Gaussian-state return (density-operator return on the finite samples specified above). It does not require preservation of an external purification. For a general non-Gaussian state sharing the same covariance, the diagonal phases outside the plateaus may change higher correlations, so this construction establishes no corresponding positive state-return theorem.

%% file: regularity_appendix.tex
\section{Generic projectors and the logarithmic class}\label{app:regularity}
The substantial external input in the exact finite-band argument is the resolution theorem of Bierstone and Milman~\cite[Sections 2--5 and Theorem 5.9]{bierstone2001}. We state the application carefully because neither general quasianalytic Weierstrass preparation nor removal of every isolated projector singularity is available.

\subsection{A bounded quotient on a real surface}
\paragraph{Bounded-quotient extension lemma.}
Let $X$ be a connected compact real-analytic surface, and let $N,d\in C_{\mathfrak m}(X)$ for the quasianalytic class specified in Section~\ref{sec:regularity}. Suppose $d$ is not identically zero and $N/d$ is bounded on $\{d\ne0\}$. Then there is a finite set $S\subset X$ such that $N/d$ extends to a class function on $X\setminus S$. This is a scalar statement; applying it entrywise gives the matrix extension used in the theorem.

\emph{Proof.} The resolution theorem for the principal ideal $(d)$ gives a proper composite $\sigma:X'\to X$ of finitely many admissible smooth-center blowups. In each relevant local chart,
\begin{equation}\label{eq:resolved-denominator}
 d\circ\sigma=u(x)x_1^{a_1}x_2^{a_2},\qquad u(x)\ne0.
\end{equation}
All functions and coordinate changes lie in the class. On a real surface, blowing up a smooth codimension-one center is an isomorphism. Every nontrivial center is therefore zero-dimensional. Properness and compactness reduce the centers over the surface to finitely many points. The images of these centers form a finite set $S\subset X$, and $\sigma$ is a class diffeomorphism over $X\setminus S$.

Fix $x_2\ne0$ in a resolved chart. Boundedness of the quotient as $x_1\to0$ forces the first $a_1$ transverse Taylor coefficients of $N\circ\sigma$ to vanish. Continuity gives their vanishing also at $x_2=0$. Repeated division by a coordinate, an available class operation, yields
$N\circ\sigma=x_1^{a_1}N_1$ with $N_1$ in the class. Repeating in $x_2$ yields $N_1=x_2^{a_2}N_2$. Division by the nonvanishing $u$ gives a class extension of the quotient in the chart. The extensions agree on the dense complement of the coordinate divisors and hence agree throughout overlaps. Descending through $\sigma$ gives an extension on $X\setminus S$.

This proves only a punctured-surface extension. Its values above an exceptional fiber need not descend to a single value at the corresponding point of $S$. We neither orient nor integrate over the resolved surface; a real point blowup can change orientability. All topological integration takes place on the original torus.

\subsection{The generic kernel and range projectors}
For a finite matrix $H\in C_{\mathfrak m}$, put $Z=H^*H$ and $q=\max\operatorname{rank}Z$. If $q=0$, the kernel is the full constant space. Otherwise $e_q(Z)$ is a nonzero class function. Quasianalytic unique continuation makes its nonzero set dense. On that set, the polynomial
\begin{equation}
 p_Z(t)=t^q-e_1(Z)t^{q-1}+\cdots+(-1)^qe_q(Z)
\end{equation}
vanishes on every nonzero eigenvalue of $Z$, and $p_Z(0)=(-1)^qe_q(Z)$. Hence \eqref{eq:kernel-formula} is exactly the orthogonal projector onto $\ker H$. Its entries have absolute value at most one. The denominator $e_q(H^*H)$ is real-valued. For each complex numerator entry, apply bounded division separately to its real and imaginary parts using that same denominator. Applying the bounded-quotient argument entrywise and taking the union of the finitely many exceptional sets gives a class matrix on $\T^2\setminus S$. Hermiticity, idempotence and its generic rank persist there by continuity. This is the continuation of the generic projector; at a rank-drop point it need not equal the projector onto the full pointwise kernel. No continuation through the exceptional set is asserted. The corresponding range projector is obtained as the complement of the kernel projector of the adjoint matrix.

For the converter obstruction, use $H=\mathcal R^*$, with $\mathcal R$ from \eqref{eq:krylov}, and take the complementary kernel projector. On the dense maximal-rank set this is exactly the $Q$ supplied by Proposition~\ref{prop:pure-reduction}. Its return identity holds on the intersection with a full-measure set, which is dense, and therefore throughout the punctured torus. For the resource obstruction, take $H=I-F$. Spectral projection of the exact return equation at eigenvalue one gives
\begin{equation}
 U(P_{\rm in}\oplus Q_1)U^*=P\oplus Q_1,
\end{equation}
where $Q_1$ is the eigenvalue-one projector of $F$ on its generic-rank set. No spectral gap uniform over the torus is required.

\subsection{Why the singular catalyst cancels}
For smooth projectors $R_0$ and $R_1=UR_0U^*$ on any patch, take a local orthonormal frame $V$ for $R_0$. The trace of the connection difference between $UV$ and $V$ is
\begin{equation}
 \tr\bigl[V^*U^*\dd U V\bigr]
 =\tr(R_0U^*\dd U).
\end{equation}
Taking its exterior derivative proves the transgression identity. Set $R_0=P_{\rm in}\oplus\widetilde Q$. Additivity of the Chern form cancels $c_1(\widetilde Q)$ on both sides before any integration. The remaining one-form satisfies, for a tangent vector $\tau$,
\begin{equation}
 |\alpha(\tau)|\le\frac{n+m}{2\pi}\norm{\partial_\tau U}.
\end{equation}
Its bound involves no derivative of $\widetilde Q$. The boundary of the torus with radius-$\rho$ disks removed around $S$ has length $2\pi|S|\rho$ for sufficiently small $\rho$. Stokes' theorem therefore makes the integral of the Chern-form difference tend to zero. The globally $C^2$ target projectors allow the deleted disks to be restored. This proves Theorem~\ref{thm:qa} without assigning a Chern number to a singular catalyst projector on the entire torus.

\subsection{Derivative and Fourier descriptions}
For $\mathfrak m_j=[\log(e+j)]^{\gamma j}$, logarithmic convexity and differentiation closure hold, and the quasianalytic sum has the convergence behavior of $\sum_j[j(\log j)^\gamma]^{-1}$. For $\gamma>0$, the direct torus uniqueness statement and complementary compact-support construction are consistent with the Ingham-type theorem of Bhowmik, Ray, and Sen~\cite[Theorem 2.7]{bhowmik2016}. The case $\gamma=0$ uses real-analytic uniqueness; the cited theorem assumes a decay ratio tending to zero and does not directly include constant ratio. Here we also need the derivative formulation to apply the matrix projector argument.

Suppose first that $h$ has the Fourier envelope in \eqref{eq:phi-profile}. Splitting off half of its exponential makes the lattice sum absolutely convergent, and for $j=|\alpha|$ gives
\begin{equation}\label{eq:envelope-to-derivative}
 \norm{\partial^\alpha h}_\infty
 \le C_1\sup_{r\ge0} r^j e^{-(a/2)\phi_\gamma(r)}.
\end{equation}
Choose $R_j=K(j+1)[\log(e+j)]^\gamma$. For $r=R_jt$ and $t\ge1$,
\begin{equation}
 \phi_\gamma(r)\ge
 \frac{c_KK(j+1)t}{(1+\log t)^\gamma},
\end{equation}
where $c_K$ can be chosen of order $[\log(e+K)]^{-\gamma}$. Since $(1+\log t)^\gamma\log t/t$ is bounded and $Kc_K\to\infty$, a fixed sufficiently large $K$ bounds the supremum in \eqref{eq:envelope-to-derivative} by $R_j^j$. The inequality $j!\ge(j/e)^j$ absorbs the remaining power into an exponential constant, giving the class derivative bound. Low orders are absorbed into $C_1$.

Conversely, integrate by parts $j$ times in a coordinate with $|x_i|\ge|x|/\sqrt2$. The derivative bound gives
\begin{equation}
 |\widehat h_x|\le A\inf_{j\ge0}
 \frac{(B\sqrt2)^j j![\log(e+j)]^{\gamma j}}{|x|^j}.
\end{equation}
Choosing $j$ to be a sufficiently small fixed multiple of $|x|/[\log(e+|x|)]^\gamma$, and using $j!\le j^j$, gives the claimed Fourier profile with changed positive constants. This establishes class equivalence, not equality of numerical budgets. Uniform bounds for a fixed-time homotopy give the corresponding uniform generator envelope.

\subsection{Qualitative positivity at a compact budget}
Fix the dimensions, $P_0$, a nonzero-Chern $C^2$ target $P$, and a common converter envelope with fixed $K_0,a$ and $0\le\gamma\le1$. Suppose a sequence $(U_j,F_j)$ had integrated residual tending to zero. Uniformly summable Fourier tails and compactness of the finitely many low Fourier coefficients give a uniformly convergent subsequence $U_j\to U$. Its limit remains unitary and retains the same coefficient envelope. Entrywise weak-* compactness in $L^\infty$ gives a further subsequence $F_j\rightharpoonup^*F$, with $0\le F\le I$.

Uniform convergence of $U_j$ allows their factors to be replaced by $U$ in the covariance expression with an error tending uniformly to zero. Weak-* convergence then passes $U(0\oplus F_j)U^*$ and $F_j$ to their limits. The vanishing integrated norm forces the limiting residual to vanish almost everywhere. This contradicts Theorem~\ref{thm:qa}. A strictly positive integrated-error infimum therefore exists. This proof supplies no explicit modulus in the original budget and no such compactness claim when only the resource is bounded and the control is unrestricted.

%% file: quantitative_appendix.tex
\section{Derivative budgets and finite samples}\label{app:quantitative}
\subsection{The derivative-ratio certificate}
Use the directional derivative budget \eqref{eq:derivativebudget}, with $M_0=1$, positive logarithmically convex $(M_j)$, and $\mathcal A(j)=M_j/M_{j-1}$ extended as specified in the main text.
Set
\begin{equation}\label{eq:bangbudget}
\begin{aligned}
J&=\lceil\log(2H)\rceil,\\
N_*&=\min\left\{n\ge J+1:\sum_{j=J+1}^{n}\frac1{\mathcal A(j)}\ge e\right\},\\
g_*&=\sup_{1\le s\le2N_*}\frac{s\mathcal A'(s)}{\mathcal A(s)},\\
G_*&=4e^{4+g_*},\qquad q_*=(2G_*)^{-4N_*}.
\end{aligned}
\end{equation}
One-sided derivatives are used for piecewise-linear interpolation. A finite upper bound on $g_*$ may replace the displayed supremum.

\subsection{The scalar Remez argument}
We use the real-valued Remez theorem of Nazarov, Sodin, and Volberg~\cite[Theorem B]{nsv2004}, with their derivative-ratio and Bang-degree conventions. Assume first that $\varepsilon\le1/2$ and set $s=\sqrt{1-\varepsilon^2}$. The transfer reduction \eqref{eq:twopeaks} gives points $k_+,k_-$ where $|a|,|b|$ are respectively at least $s$. Join them by a shortest lifted torus segment $k(t)$, allowing the constant segment if they coincide. Choose fixed phases matching the two peak values and define
\begin{equation}
 g_+(t)=H^{-1}\Re(e^{-i\theta_+}a(k(t))),\qquad
 g_-(t)=H^{-1}\Re(e^{-i\theta_-}b(k(t))).
\end{equation}
Then $|g_\pm^{(j)}|\le M_j$ and
\begin{equation}
 s/H\le\norm{g_\pm}_{[0,1]}\le1/H\le1/e.
\end{equation}
For either function, its Bang degree $n_g$ is the largest integer $n$ for which
\begin{equation}
 \sum_{\log(\norm g_{[0,1]}^{-1})<j\le n}\frac1{\mathcal A(j)}<e.
\end{equation}
The upper norm bound makes this degree positive. Since
$\log(\norm g^{-1})\le\log(H/s)<\log(2H)\le J$, the definition of $N_*$ gives $n_g\le N_*-1$.

The two closed sets
\begin{equation}
 E_+=\{t:|a(k(t))|\le\sqrt{c_{\rm iso}\varepsilon}\},\quad
 E_-=\{t:|b(k(t))|\le\sqrt{c_{\rm iso}\varepsilon}\}
\end{equation}
cover $[0,1]$, so one has length at least $1/2$. Apply the cited Remez inequality to the corresponding real function. Its derivative-ratio factor is bounded by $G_*$, giving
\begin{equation}
 \frac{s}{H}\le\norm g_{[0,1]}
 \le(2G_*)^{2N_*}\frac{\sqrt{c_{\rm iso}\varepsilon}}{H}.
\end{equation}
Squaring and rearranging gives $c_{\rm iso}\varepsilon\ge q_*(1-\varepsilon^2)$ and Theorem~\ref{thm:qa-budget}. For $\varepsilon>1/2$ the stated small lower bound is automatic. The normalization $H\ge e$, the real projections, and elimination of $f$ before restricting to a segment are all needed for this application. The finite-order argument uses derivative bounds through $2N_*$; full quasianalyticity is a sufficient way to ensure the stopping index exists.

\subsection{Budgets that can be supplied numerically}
For the logarithmic ratios used in the main text, the sequence itself is
\begin{equation}
 M_j=\kappa^j j!\prod_{\ell=1}^j[\log(e+\ell)]^\gamma.
\end{equation}
This yields the stated $g_*\le1+\gamma$. At an exponential Wiener budget, let $d_* =\pi\sqrt2$ and $\kappa=d_*/a$. The inequality $x^j\le j!e^x$ proves the directional derivative bound. The defining sum for $N_*$ reduces to
\begin{equation}
 \sum_{j=J+1}^{N_*}\frac1j\ge e\kappa.
\end{equation}
The explicit upper index
\begin{equation}
 \overline N=\left\lceil(J+1)e^{e\kappa}\right\rceil
\end{equation}
is sufficient by comparison with the logarithmic integral. Replacing $N_*$ by this larger index weakens but preserves the floor.

An almost exponential coefficient envelope also determines a direct moment certificate. Put
\begin{equation}\label{eq:moment-budget}
\begin{aligned}
 b_x&=K_0 e^{-a\phi_\gamma(|x|)},\quad
 H=\max\{e,\sum_x b_x\},\quad M_0=1,\\
 M_j&=H^{-1}\sum_{x\in\Z^2} b_x(d_*|x|)^j,\qquad j\ge1.
\end{aligned}
\end{equation}
These are moments of a probability measure: put mass $b_x/H$ at $d_*|x|$ and the unused mass at zero. The full sequence, including $M_0$, is logarithmically convex. Termwise differentiation gives the required derivative budget.

The optimization in Appendix~\ref{app:regularity} gives
$M_j^{1/j}\le K_1j[\log(e+j)]^\gamma$ after changing constants. For $0\le\gamma\le1$, the sum of $M_j^{-1/j}$ diverges. The classical Carleman inequality
\begin{equation}
 \sum_{j\ge1}(a_1\cdots a_j)^{1/j}
 \le e\sum_{j\ge1}a_j
\end{equation}
with $a_j=M_{j-1}/M_j$ therefore implies divergence of $\sum1/\mathcal A(j)$. The stopping index is finite. Piecewise-linear interpolation permits the computable estimate
\begin{equation}
 g_*\le\max_{1\le j<2N_*}
 (j+1)\left[\frac{\mathcal A(j+1)}{\mathcal A(j)}-1\right].
\end{equation}
All lattice moments converge, but evaluating this certificate requires certified truncation tails. Neither a rapid algorithm for extremely large $N_*$ nor a certified numerical evaluation of the boundary-profile moments is claimed. The supplied demonstrations use the simpler finite ratio sums.

\subsection{Integrated error and joint-state lower bounds}
Let $L_U,L_P$ be Euclidean Lipschitz constants in operator norm, and let $\delta>0$ be a scalar or isotropic uniform lower bound from Section~\ref{sec:accuracy}. Define
\begin{equation}\label{eq:pointwise-minimum}
 h(k)=\min_{0\le s\le1}
 \norm{U(k)(P_0\oplus sI_m)U(k)^*-(P(k)\oplus sI_m)}.
\end{equation}
Comparing at a fixed $s$ before taking infima shows that $h$ is Lipschitz with constant $\ell=2L_U+L_P$. Moreover $\max h\ge\delta$. Indeed, deterministic minimization over the finite grid $s\in\{0,1/j,\ldots,1\}$ gives a measurable occupation with residual at most $h+1/j$. If $\max h<\delta$, sufficiently large $j$ contradicts the uniform theorem. This uses the fact that the residual is 1-Lipschitz in scalar $s$; no smooth optimizer is assumed.

The actual residual is at least $h$ pointwise. Let $r_0=\min\{1,\delta/(2\ell)\}$ when $\ell>0$, and $r_0=1$ otherwise. On the torus ball of radius $r_0$ around a maximum, $h\ge\delta/2$, so
\begin{equation}\label{eq:integrated-floor}
 \int_{\T^2}\norm{\Delta_f(k)}\,\dd\mu(k)
 \ge\frac{\delta r_0^2}{8\pi}.
\end{equation}
Spreading a topologically forced defect using a gradient bound is established geometric reasoning; Wang's fixed-rank Chern-preparation bounds provide a close comparison~\cite[Sections III--VI and Appendix C]{wang2026}. Here the occupation is minimized first, so its derivatives never enter.

For an $L\times L$ momentum grid sampling the same continuum $U$ and $P$, with scalar/isotropic diagonal catalyst covariance blocks as above, the covering radius is $\pi\sqrt2/L$. A nearest grid point to a maximum of $h$ yields
\begin{equation}\label{eq:sample-trace-floor}
 \distT_{\rm joint}\ge
 \max\left\{0,\delta-\frac{\pi\sqrt2}{L}(2L_U+L_P)\right\}.
\end{equation}
To justify the state step, a normalized fermionic mode occupation $a^*a$ is an effect between zero and identity. Its expectation difference is bounded by the joint trace distance. Maximizing over eigenvectors of the sampled covariance residual proves the claim.

For the arbitrary two-band factor theorem the same finite-sample conclusion holds with
$\delta=\max\{0,b^2/(200K)-\eta\}$ and with the minimum in \eqref{eq:pointwise-minimum} taken over all $2\times2$ positive contractions $F$. Compactness gives a finite net and deterministic measurable minimizers with arbitrarily small residual error; the same Lipschitz estimate follows by comparing at the same $F$. On a finite sample, even a non-Gaussian catalyst correlated between momenta has diagonal covariance blocks $0\le F(k,k)\le I$. The momentum-diagonal converter transforms each such block by the stated formula, so the one-body-observable argument still supplies the necessary joint-state lower bound.

These results require a common continuum extension and its fixed budgets. They do not cover unrelated finite-grid unitaries, establish full-state closeness from covariance closeness, or imply a lower bound for the translation-breaking circuit construction.

%% file: factor_appendix.tex

\section{Two-band bounds with transfer conditioning}\label{app:factor}
\subsection{Joint return and output replacement}\label{app:output-replacement}
The error relevant to catalysis is the error of the entire returned pair.
Write the globally defined single-particle unitary in target--catalyst blocks,
\begin{equation}\label{eq:lf-block-converter}
 U(k)=\begin{pmatrix}A(k)&B(k)\\C(k)&D(k)\end{pmatrix},
 \qquad k\in\T^2,
\end{equation}
and let
\begin{equation}\label{eq:lf-joint-error}
 \varepsilon=\esssup_{k\in\T^2}
 \left\|U(P_0\oplus F)U^*-(P\oplus F)\right\|.
\end{equation}
Here $F(k)$ is a measurable positive contraction. These estimates concern
necessary covariance conditions; returning a general non-Gaussian state's
covariance does not establish return of that state or of its purification.

An auxiliary pure projector will be useful, but small return error does not
force $F$ to be close to that projector. The following output estimate is what
allows the proof to accommodate weakly coupled and exactly dark modes.

\begin{lemma}[Output balance]\label{lem:late-balance}
Let $U$ be a unitary block matrix with an $m$-dimensional catalyst block $D$.
For any catalyst matrix $H$,
\begin{equation}\label{eq:lf-output-balance}
 \|BHB^*\|\le m\|H-DHD^*\|.
\end{equation}
\end{lemma}
\begin{proof}
Unitarity gives $B^* B=I-D^* D$, and hence
\begin{equation}\label{eq:lf-output-telescope}
 \sum_{j=0}^{J}\|BD^j\|_F^2
 =m-\tr\bigl((D^*)^{J+1}D^{J+1}\bigr)\le m.
\end{equation}
In particular $BD^j\to0$. With $S=H-DHD^*$, iteration yields
\begin{align}
 BHB^*
 &=\sum_{j=0}^{J}BD^jS(D^*)^jB^*\nonumber\\
 &\quad+BD^{J+1}H(D^*)^{J+1}B^*.
\end{align}
The last term tends to zero, and the norm of the sum is bounded by
$\|S\|\sum_j\|BD^j\|^2\le m\|S\|$.
\end{proof}
The estimate bounds the part of $H$ visible in the target output. It does not
invert the Stein operator $H\mapsto H-DHD^*$ and does not require its
invertibility.

For the rest of this section the target and catalyst each have two orbitals,
$P_0=\operatorname{diag}(1,0)$, and $P$ is a $C^2$ rank-one projector with
$\Ch(P)\ne0$. Put
\begin{equation}
 v=Ce_1,\qquad w=Ce_2.
\end{equation}
If $Q$ is any smooth rank-one catalyst projector, define
$R_0=P_0\oplus Q$ and
\begin{equation}
 R_1=UR_0U^*=\begin{pmatrix}T&Y\\Y^*&X\end{pmatrix}.
\end{equation}
The wrong-sector leakage is
\begin{align}\label{eq:lf-leakage-definition}
 \ell={}&\|(I-Q)v\|^2+\|Qw\|^2\nonumber\\
 &+\|QD(I-Q)\|_F^2+\|(I-Q)DQ\|_F^2.
\end{align}
An exact trace calculation, using $R_1^2=R_1$, gives
\begin{equation}\label{eq:lf-leakage-identity}
 \ell=\|X-Q\|_F^2+\tr(X-X^2),
 \qquad X-X^2=Y^* Y.
\end{equation}
Consequently $\|R_1-(T\oplus Q)\|\le\sqrt{2\ell}$.
The actual bottom covariance residual has norm at most $\varepsilon$.
Applying Lemma~\ref{lem:late-balance} to $H=F-Q$ then gives
\begin{equation}\label{eq:lf-replacement-bound}
 \|UR_0U^*-(P\oplus Q)\|
 \le3\varepsilon+(2+\sqrt2)\sqrt\ell.
\end{equation}
The comparison first holds almost everywhere. Its replacement-projector quantities are continuous, so the bound extends to every momentum. This comparison does not assert that $F\simeq Q$. It compares two genuine
projectors after replacing the occupation only at the level needed for the
output estimate.

\subsection{A two-band transfer bottleneck}\label{app:transfer-bottleneck}
The next theorem imposes no global eigenframe or regularity on $F$.
Its conditioning is stated directly in terms of the physical converter.
Define the attained transfer minima
\begin{equation}
 b_+=\min_k\|Ce_1\|,\qquad b_-=\min_k\|Ce_2\|.
\end{equation}

\begin{theorem}[Transfer bottleneck]\label{thm:late-bottleneck}
Suppose every entry of $U:\T^2\to U(4)$ has Laurent support
$|q_x|,|q_y|\le R$, where $R$ is a nonnegative integer. Under the preceding
hypotheses, every measurable $0\le F\le I_2$ obeys
\begin{equation}\label{eq:lf-transfer-floor}
 \varepsilon\ge\frac{2^{-16R}}{64}\max\{b_+^2,b_-^2\}.
\end{equation}
\end{theorem}
In particular, approaching zero error at a fixed radius forces both
transfer columns to develop bottlenecks. If both attained minima are zero,
\eqref{eq:lf-transfer-floor} gives zero; their zeros need not coincide.

\subsubsection{Eliminating the occupation}
Right multiplication of the joint residual by $U$ gives approximate
intertwining. Its bottom blocks imply
\begin{equation}\label{eq:lf-intertwining-minors}
 \|(I-F)v\|,\ \|Fw\|,\ \|[D,F]\|\le\varepsilon.
\end{equation}
Hermiticity of $F$ gives the same bound for $[D^*,F]$.
For $z=Dv$ or $D^* v$,
\begin{equation}
 |w^* v|\le2\varepsilon,\qquad
 |w^* z|\le3\varepsilon.
\end{equation}
The two-dimensional exterior identity
\begin{equation}
 (w^* x)z-(w^* z)x
 =\det[x,z]\begin{pmatrix}-\overline w_2\\\overline w_1\end{pmatrix}
\end{equation}
therefore proves
\begin{equation}\label{eq:lf-minor-products}
 \begin{split}
 |\det(v,Dv)|\,\|w\|&\le5\varepsilon,\\
 |\det(v,D^* v)|\,\|w\|&\le5\varepsilon.
 \end{split}
\end{equation}
The corresponding estimates with $v,w$ exchanged follow by complementing
the occupations. Once $F$ has been eliminated, these expressions are
continuous, so their almost-everywhere bounds hold on the whole torus.

The sections $PAe_1$ and $(I-P)Ae_2$ cannot be everywhere nonzero: either
would provide a global frame of a line bundle with nonzero Chern number.
At a zero of the appropriate section, approximate intertwining and
unitarity give
\begin{equation}\label{eq:lf-opposite-peaks}
 \|v\|_\infty,\ \|w\|_\infty\ge\sqrt{1-\varepsilon^2}.
\end{equation}
This is the topological input before projector comparison.

\subsubsection{Propagating the minor estimates}
For a Laurent polynomial of coordinate half-widths $(a,b)$, the standard
Mahler-measure coefficient estimate is
$\|p\|_\infty\le2^{2(a+b)}M(p)$.
Multiplicativity of $M$ consequently gives
\begin{equation}\label{eq:lf-mahler-product}
 \left\|\prod_jp_j\right\|_\infty
 \ge2^{-2\sum_j(a_j+b_j)}\prod_j\|p_j\|_\infty.
\end{equation}
If $\varepsilon<1/2$, a fixed coordinate of $w$ has supremum greater than
$1/2$. The two minors in \eqref{eq:lf-minor-products} have radius at most
$3R$, while that coordinate has radius $R$. Thus
\begin{equation}\label{eq:lf-minor-global}
 \|\det(v,Dv)\|_\infty,
 \ \|\det(v,D^* v)\|_\infty
 \le10\varepsilon\,2^{16R}.
\end{equation}
The adjoint has the same Fourier radius, so both leakage directions are
charged.

\subsubsection{A global auxiliary projector}
If $b=b_+>0$, set $Q=vv^*/\|v\|^2$. This is smooth globally,
although it generally does not have finite Fourier range. Direct
rank-one geometry and \eqref{eq:lf-minor-global} imply
\begin{equation}
 \ell\le\frac{4\varepsilon^2}{b^2}
       +\frac{200\varepsilon^2\,2^{32R}}{b^4}
 \le\frac{204\varepsilon^2\,2^{32R}}{b^4}.
\end{equation}
If $\varepsilon<b^2 2^{-16R}/64$, then
\eqref{eq:lf-replacement-bound} is less than one because
$3+(2+\sqrt2)\sqrt{204}<64$.
Norm-close orthogonal projectors have isomorphic bundles. Since $U$ is
global, this would give
\begin{equation}
 \Ch(P_0)+\Ch(Q)
 =\Ch(P)+\Ch(Q),
\end{equation}
a contradiction. Complementing $P_0,P,F$ proves the bound involving $b_-$
and hence Theorem~\ref{thm:late-bottleneck}.

\subsection{Common transfer factors}\label{app:common-factors}
Individual transfer minima can vanish on entire curves. A supplied common
Laurent factor allows those curves to be removed from the estimates without
normalizing a transfer vector at its zeros.

Assume that Laurent polynomials $g$ and $\widetilde C$ satisfy
\begin{equation}\label{eq:lf-factor-hypotheses}
 \begin{gathered}
 C_*=g\widetilde C,\qquad
 \|C-C_*\|_\infty\le\eta\le\tfrac18,\qquad
 \|g\|_\infty=1,\\
 \widetilde\beta(k)^2
 =\|\widetilde C e_1\|^2+\|\widetilde C e_2\|^2
 \ge b^2>0.
 \end{gathered}
\end{equation}
The block $C_*$ need not belong to a separate exactly unitary converter.
All other blocks in the proof remain those of the actual $U$.
Let $\boldsymbol r,\boldsymbol s,\boldsymbol t$ be coordinate half-widths
of $U,g,\widetilde C$, respectively, and put
\begin{equation}\label{eq:lf-factor-degree}
 \begin{split}
 E&=6(s_x+s_y+t_x+t_y)+2(r_x+r_y),\\
 K&=2^E.
 \end{split}
\end{equation}

\begin{theorem}[Robust factor-conditioned floor]\label{thm:factor}
Under \eqref{eq:lf-factor-hypotheses}--\eqref{eq:lf-factor-degree},
\begin{equation}\label{eq:lf-factor-floor}
 \varepsilon+\eta\ge\frac{b^2}{200K}.
\end{equation}
\end{theorem}
No pointwise lower bound on $|g|$ is required. Its zeros may contain curves
with multiplicities allowed by the stated degrees. The theorem retains a
positive minimum for the \emph{reduced} transfer and charges the factor and
reduced degrees. It does not supply an explicit error floor depending only
on the original converter radius for every arbitrary matrix occupation.

\subsubsection{Weighted identities and polynomial cancellation}
Write $e=\varepsilon+\eta$, $v_*=C_*e_1$, $w_*=C_*e_2$, and
$\widetilde v=\widetilde C e_1$, $\widetilde w=\widetilde C e_2$.
Approximate intertwining and the defect bound give
\begin{equation}
 \begin{gathered}
 \|(I-F)v_*\|,\ \|Fw_*\|\le e,\\
 \|[D,F]\|,\ \|[D^*,F]\|\le\varepsilon,
 \qquad\|v_*\|,\|w_*\|\le\tfrac98.
 \end{gathered}
\end{equation}
Consequently
\begin{equation}\label{eq:lf-weighted-inner-minor}
 \begin{split}
 |v_*^* w_*|&\le\tfrac94 e,\\
 |\det(v_*,Dv_*)|\,\|w_*\|&\le7e,
 \end{split}
\end{equation}
with the same estimate for $D^*$ and for the exchanged columns.
As before, the occupation is eliminated before the resulting continuous
inequalities are extended to every momentum.

Suppose, for a contradiction, that $e<b^2/(200K)$.
At a point where $|g|=1$, $\|\widetilde C\|\le9/8$, so
$b^2\le81/32$. Equation~\eqref{eq:lf-opposite-peaks} then implies that both
reduced column suprema exceed $3/4$.
Apply \eqref{eq:lf-mahler-product} to $|g|^2$ times the reduced inner product,
and to $g^3$ times a reduced minor and a fixed scalar component of the
opposite reduced column. The latter component may be chosen by a constant
unit linear functional attaining the vector supremum. The exponent in
\eqref{eq:lf-factor-degree} accounts for all factors and the actual $D$ block.
One obtains
\begin{equation}\label{eq:lf-reduced-inner-minors}
 \begin{split}
 |\widetilde v^*\widetilde w|&\le\tfrac94 eK,\\
 a&\le\tfrac{28}{3}eK\le10eK,
 \end{split}
\end{equation}
where $a$ is the largest of the four reduced forward/adjoint minor
supremum norms. These estimates do not divide by $g$ at any zero.

\subsubsection{The reduced global projector}
Set $\alpha=(9/8)eK$. The top spectral projector $Q$ of
\begin{equation}
 S=\widetilde v\widetilde v^*
   -\widetilde w\widetilde w^*
\end{equation}
is smooth globally because its gap obeys
\begin{equation}
 G=\sqrt{\widetilde\beta^4
           -4|\widetilde v^*\widetilde w|^2}
   \ge\tfrac12\widetilde\beta^2.
\end{equation}
It need not possess a global eigenvector. At a point where the first
column is larger, compare $Q$ with its normalized projector; where the
second is larger, compare with the complementary normalized projector.
These pointwise comparisons do not define $Q$. To detail the estimate, put
$s=\|\widetilde v\|^2$, $t=\|\widetilde w\|^2$ and
$c=\widetilde v^*\widetilde w$. If $s\ge t$, let
$Q_v=\widetilde v\widetilde v^*/s$ and
$S_0=sQ_v-t(I-Q_v)$. Direct rank-one algebra gives
\begin{equation}
 \|S-S_0\|=|c|\sqrt{t/s}\le2\alpha.
\end{equation}
Projecting a normalized top eigenvector of $S$ onto the lower eigenspace
of $S_0$, whose eigenvalue separation is $s+t$, gives
\begin{equation}
 \|Q-Q_v\|\le\frac{2\alpha}{\widetilde\beta^2-2\alpha}
 \le\frac{4\alpha}{\widetilde\beta^2}.
\end{equation}
The contradiction hypothesis ensures $\alpha<b^2/8$.
It follows that $\|(I-Q)\widetilde v\|\le4\alpha/\widetilde\beta$,
while $\|Q\widetilde w\|\le(4+2\sqrt2)\alpha/\widetilde\beta$.
If $t\ge s$, use $I-\widetilde w\widetilde w^*/t$ instead.
For either local comparison, the two relevant minors bound the two
off-diagonal blocks of $D$ by $2a/\widetilde\beta^2$.
Replacing the comparison projector by $Q$ costs at most
$8\alpha/\widetilde\beta^2$. Thus the global projector satisfies
\begin{equation}\label{eq:lf-reduced-leakage}
 \begin{split}
 \|(I-Q)\widetilde v\|,\ \|Q\widetilde w\|
  &\le\frac{7\alpha}{\widetilde\beta},\\
 \|QD(I-Q)\|,\ \|(I-Q)DQ\|
  &\le\frac{2a+8\alpha}{\widetilde\beta^2}
   \le\frac{28\alpha}{\widetilde\beta^2}.
 \end{split}
\end{equation}
The physical vector leakages are at most
$7\alpha/\widetilde\beta+\eta$, since $|g|\le1$.
Thus
\begin{align}
 \sqrt\ell
 &\le\frac{\alpha}{b^2}\sqrt{98b^2+1568}
       +\sqrt2\eta\nonumber\\
 &\le\frac{53eK}{b^2}.
\end{align}
The inequalities $b^2\le81/32$ and
$43(9/8)+(81/32)\sqrt2<53$ justify the last constant.
Equation~\eqref{eq:lf-replacement-bound} now gives
\begin{equation}
 \|U(P_0\oplus Q)U^*-(P\oplus Q)\|
 \le\frac{200eK}{b^2}<1.
\end{equation}
The same Chern cancellation as before is impossible. This proves
Theorem~\ref{thm:factor}, including its weak inequality by strict
contradiction.

\subsubsection{Why conditioning remains necessary in this formula}
A radius-one unitary formed from two independent target--catalyst rotations
can have
\begin{equation}
 C_\theta(x)=\operatorname{diag}(\sin x,\sin(x+\theta)),
 \qquad0<\theta<\tfrac\pi2.
\end{equation}
Its transfer entries have Laurent greatest common divisor one, both column
suprema are one, and
\begin{equation}
 \min_x\|C_\theta(x)\|_F^2=1-\cos\theta\longrightarrow0.
\end{equation}
Thus bounded degree and removal of exact common factors do not establish a
uniform reduced minimum. This is a counterexample to that proof shortcut,
not to the existence of a different coefficient-uniform estimate.
The robust theorem does cover sufficiently small neighborhoods of a
certified factorization, with the defect explicitly subtracted from the
floor.

%% file: compilation_appendix.tex
\section{Finite-size Gaussian compilation}\label{app:compilation}
The local factorization below is a one-particle version of Hamiltonian-simulation patch methods of Haah, Hastings, Kothari, and Low~\cite{hhkl2020}; adjacent two-mode synthesis is likewise established technology~\cite{clements2016}. Their role here is to turn the fixed catalytic construction into a joint finite-system error guarantee.

Let $N=L^2$ cells carry a fixed number $d$ of fermionic modes. Suppose the piecewise-continuous Hermitian generator on $0\le t\le1$ satisfies
\begin{equation}\label{eq:app-weighted-bound}
 \norm{h(t)}_{a,\omega}:=
 \max\left\{
 \sup_x\sum_y\norm{h_{xy}(t)}e^{a\omega(\operatorname{dist}(x,y))},
 \sup_y\sum_x\norm{h_{xy}(t)}e^{a\omega(\operatorname{dist}(x,y))}
 \right\}\le J,
\end{equation}
where $\omega(0)=0$, $\omega$ is increasing and subadditive and all constants are uniform in $L$. Distances are periodic lattice distances. Periodizing the infinite-lattice Fourier kernel preserves this bound. The choices relevant here are $\omega(r)=r^{1/s}$ and
\begin{equation}
 \omega_\gamma(r)=\int_0^r\frac{dt}{\log^\gamma(e+t)}
 \asymp\frac{r}{\log^\gamma(e+r)},\qquad\gamma>1.
\end{equation}
The latter is increasing and concave, hence subadditive.

\subsection{Weighted propagation and patch factors}
Subadditivity makes the weighted two-sided Schur norm submultiplicative. The Schur test and Dyson series give
\begin{equation}
 \norm{U(t,u)}_{a,\omega}\le e^{J|t-u|},\qquad
 \norm{P_XU(t,u)P_Y}\le e^{J|t-u|-a\omega(r)}
\end{equation}
when $X,Y$ have separation $r$. Restricting a Hamiltonian to a region or deleting cross-boundary couplings preserves $J$. Truncating hops beyond range $q$ gives
\begin{equation}
 \norm{h-h^{(q)}}\le J e^{-a\omega(q)},\qquad
 \norm{U-U^{(q)}}\le J e^{-a\omega(q)}.
\end{equation}
The truncated Hamiltonian retains its original weighted bound.

For $h^{(q)}$, partition the $x$ circle into core strips. Delete couplings between cores to obtain $h_0$, and write $h^{(q)}-h_0=\sum_i v_i$. A boundary patch $B_i$ contains $b$ cells on either side of its boundary, with $b>q$, and the patches are disjoint. The support $A_i$ of $v_i$ lies within distance $q$ of that boundary. Decouple $h_0$ across the outer edges of $B_i$, obtaining $h_{\rm dec}$ and $W=h_0-h_{\rm dec}$. The support of $W$ lies near those edges, at separation at least $b-2q$ from $A_i$.

For fixed $t$, hold $O=v_i(t)$ fixed and differentiate
\begin{equation}
 F(u)=U_0(u,0)^* U_{\rm dec}(t,u)^*
 O U_{\rm dec}(t,u)U_0(u,0).
\end{equation}
The derivative is
$iU_0^*[W(u),U_{\rm dec}(t,u)^* O U_{\rm dec}(t,u)]U_0$.
The separated-support estimate bounds its two products and yields
\begin{equation}\label{eq:app-patch-error}
 \norm{U_0(t,0)^* v_i(t)U_0(t,0)
 -U_{0,B_i}(t,0)^* v_i(t)U_{0,B_i}(t,0)}
 \le2J^2e^J e^{-a\omega(b-2q)}.
\end{equation}
No derivative of $v_i(t)$ is taken. Here the second term is extended by zero outside $B_i$.

The exact interaction-picture generator of $U_0^* U^{(q)}$ is the sum of the first terms in \eqref{eq:app-patch-error}. Replace them by the localized terms. Their disjoint supports make their propagators commute, and Duhamel bounds the error by the sum of the localization errors. Each patch propagator is exactly
$U_{0,B_i}^* U_{0,B_i+v_i}$ at final time. Thus the resulting product has three layers,
\begin{equation}\label{eq:app-strip-product}
 U^{(q)}\simeq
 \left(\prod_{\rm cores}U_{\rm core}\right)
 \left(\prod_{\rm patches}U_{0,B}^*\right)
 \left(\prod_{\rm patches}U_{0,B+v}\right).
\end{equation}
This is matrix-product order; chronological application is from right to left. The inverse of a time-dependent factor is its complete adjoint propagator. Negating the Hamiltonian without reversing its time order would be incorrect.

\subsection{Nine layers and the joint-state error}
For $L\ge32q$, use $n=\lfloor L/(16q)\rfloor\ge2$ cyclic cores with integer widths differing by at most one, and set $b=4q$. Their widths lie between $16q$ and $32q$; width-$8q$ patches are disjoint, every range-$q$ hop crosses at most one boundary, and the support separation is at least $2q$. These properties hold also across the periodic seam and when $n=2$.

Apply \eqref{eq:app-strip-product} first along $x$ and then along $y$ inside each strip factor. For inverse factors, decompose the forward propagator before taking reversed adjoints. This gives nine layers of disjoint rectangles, each containing $O(q^2)$ modes. Summing at most $CN$ patch errors and including truncation gives
\begin{equation}\label{eq:app-one-particle-error}
 \norm{U-U_{\rm rect}}\le CN e^{-a\omega(cq)}.
\end{equation}
For $L<32q$, synthesize the whole torus as one block; its mode count is still $O(q^2)$.

The vacuum-fixing Fock lift is $\Gamma(U)=\bigoplus_{j=0}^{dN}\wedge^jU$. Tensor-product telescoping gives
\begin{equation}
 \norm{\wedge^jU-\wedge^jV}\le j\norm{U-V},\qquad
 \norm{\Gamma(U)-\Gamma(V)}\le dN\norm{U-V}.
\end{equation}
Consequently \eqref{eq:app-one-particle-error} gives full Fock-space error at most $C_dN^2e^{-a\omega(cq)}$. Choose $q$ to make this at most $\varepsilon$. Operator-norm error between unitaries bounds the trace distance of their output density operators by the same quantity, for mixed as well as pure inputs. This controls the target and returned catalyst jointly, including their correlations.

\subsection{A linear-depth adjacent-row schedule}
A rectangular block has $M=O(q^2)$ modes. Order them along a nearest-neighbor snake path, with the fixed number of within-cell modes in sequence. To eliminate entry $(i,j)$ of an $M\times M$ unitary, where $0\le j\le M-2$ and $j+1\le i\le M-1$, act on rows $(i-1,i)$ at layer
\begin{equation}
 t(i,j)=M-1-i+2j.
\end{equation}
For current entries $a,b$ in column $j$, the rotation
\begin{equation}
 G(a,b)=\frac1{\sqrt{|a|^2+|b|^2}}
 \begin{pmatrix}\overline a&\overline b\\-b&a\end{pmatrix}
\end{equation}
annihilates the lower entry; use the identity when both vanish. At a common layer the row pairs are disjoint. The lower elimination in the same column occurred one layer earlier. Every earlier-column entry of either affected row was already removed, because
$t(i-1,j')\le t(i,j)-1$ for $j'<j$. Thus induction proves elimination without restoring earlier zeros. The remaining triangular unitary is diagonal. Reversing the adjoint rotations after a parallel phase layer synthesizes the block in at most $2M-2$ layers, with $M(M-1)/2$ two-mode rotations. The $M=1$ case needs only a phase.

All disjoint rectangles operate concurrently. Their depth is $O(q^2)$, and summing $O(q^4)$ rotations over $O(N/q^2)$ blocks gives $O(Nq^2)$ gates. The whole-system branch obeys the same bounds. With $\chi=\log(CN/\varepsilon)$ this yields
\begin{equation}\label{eq:app-compiler-rates}
 \begin{aligned}
 \omega(r)=r^{1/s}:&\quad
 D=O(\chi^{2s}),\quad G=O(N\chi^{2s}),\\
 \omega=\omega_\gamma:&\quad
 D=O\!\left(\chi^2\log^{2\gamma}(e+\chi)\right),\\
 &\quad G=O\!\left(N\chi^2\log^{2\gamma}(e+\chi)\right).
 \end{aligned}
\end{equation}
The constants are fixed before $L$ and $\varepsilon$. These are sufficient bounds with ideal continuous gate parameters and native fermionic locality. They establish neither optimality nor a corresponding local qubit circuit under an arbitrary encoding, and they exclude the cost of preparing the catalyst resource.

%% file: state_error_appendix.tex
\section{Thermal errors, reuse, and external references}\label{app:state-error}
\subsection{A buffered metal and exact sector formulas}
For the retained buffered example write $r(k)^2=4-2\cos k_x-2\cos k_y$ and $\xi=r^2-r_F^2$ with $r_F=0.6$. Confine occupied-side mixing to $r<0.4$. Keep the converter diagonal for $0.4\le r\le0.8$, including the Fermi curve. Contract its empty-side phase in the annuli $0.8<r<1.3$ and $1.3<r<1.8$. The matrices are the same occupied and empty rotations used in Appendix~\ref{app:construction}, with the retained radial buffered gluing. Every nonzero mixing region has energy separation
\begin{equation}
 \Delta=\min\{0.6^2-0.4^2,\,0.8^2-0.6^2\}=0.20.
\end{equation}
The fixed control is exact for $n_k=\mathbf 1_{\{\xi(k)<0\}}$, and also for any scalar occupation with the same pure values on the mixing regions. Target-only matching to a prescribed analytic projector leaves the errors below unchanged.

For the genuine Gibbs occupation $f_\beta=(1+e^{\beta\xi})^{-1}$ define
\begin{equation}
 p_k=|f_\beta(k)-n_k|,\quad c_k=|U_{CC}(k)|,\quad
 \lambda_k=\sqrt{1-c_k^2}.
\end{equation}
Here $U_{CC}$ is the scalar catalyst-to-catalyst entry; this subscript avoids confusing it with the transfer block $C$. The covariance defect at one momentum is
\begin{equation}
 (f_\beta-n_k)
 \bigl(U|C\rangle\langle C|U^*-|C\rangle\langle C|\bigr).
\end{equation}
Its operator norm and the full three-mode density-matrix trace distance both equal $p_k\lambda_k$. The root fidelity is $1-p_k(1-c_k)$, where root fidelity means $\tr\sqrt{\sqrt\rho\,\sigma\sqrt\rho}$. These statements follow by conditioning on the catalyst occupation: the two branches have different total particle number, the correct branch is exact, and the wrong pure branch has overlap magnitude $c_k$.

On a finite torus the gauge-invariant Gaussian input factors over momentum. Let $B_k$ be independent Bernoulli variables of parameter $p_k$. Each complete occupation pattern labels an orthogonal sector in which the two states have the same classical weight and pure-state overlap $\prod_kc_k^{B_k}$. Therefore the exact global joint trace distance is
\begin{equation}\label{eq:thermal-exact}
 \distT_{\rm joint}
 =\E_B\sqrt{1-\prod_kc_k^{2B_k}}.
\end{equation}
Define $Q_{\rm th}=\prod_k(1-p_k\lambda_k^2)$. The elementary inequalities for the square root and the tensor-product triangle bound give
\begin{equation}\label{eq:thermal-bounds}
\begin{split}
 1-Q_{\rm th}\le\distT_{\rm joint}
 \le\min\left\{1,\sqrt{1-Q_{\rm th}},\sum_kp_k\lambda_k\right\}.
\end{split}
\end{equation}
The independent root-fidelity formula is
\begin{equation}
 F_{\rm root}=\prod_k[1-p_k(1-c_k)].
\end{equation}
Equation~\eqref{eq:thermal-exact} is an expectation over patterns, not a product formula for trace distance. Direct enumeration has exponentially many terms. In numerical work one can evaluate $\lambda_k$ as $\norm{U_{SC}(k)}$ to avoid subtractive cancellation.

Where $\lambda_k\ne0$, $p_k\le e^{-\beta\Delta}$, giving \eqref{eq:thermal-main} after the circuit error is added. At fixed finite $\beta$, $p_k\lambda_k^2$ is positive on an open mixing region. Thus $Q_{\rm th}$ and $F_{\rm root}$ decay exponentially with $N$ along increasingly fine grids of this fixed protocol, and $\distT_{\rm joint}\to1$. This does not establish optimal inverse-temperature scaling over all converters.

\subsection{Reuse compares complete histories}
For one use let the joint error relative to an ideal returned product be at most $\delta_{\rm circ}+Ne^{-\beta\Delta}$. Compare the actual history after $j$ uses with the ideal product history of $j$ prepared targets and the original catalyst. Adjoining the next fresh atomic target and applying the next unitary does not increase the previous trace-distance error. Adding the one-use error gives an induction and proves \eqref{eq:reuse-main}. Earlier actual histories may contain correlations; the comparison does not reset them. To guarantee total error at most $\delta$ after $M$ uses, sufficient choices are
\begin{equation}
 \delta_{\rm circ}\le\frac{\delta}{2M},\qquad
 \beta\ge\Delta^{-1}\log(2NM/\delta).
\end{equation}
The compilation bound is used with $\chi=\log(C_0NM/\delta)$ per use. Ideal exact plateau catalysts have exact density-operator reuse. No error-correction, rethermalization or indefinite noisy-reuse claim follows.

\subsection{What changes in an external purification}
For a smooth mixed plateau occupation choose $f=\cos^2\vartheta$ with $\vartheta=0$ and $\pi/2$ on the two mixing regions, using flat steps in the inactive buffer. Put $g=\cos\vartheta\sin\vartheta$. A Gaussian purification on catalyst and reference has covariance
\begin{equation}
 K_0=\begin{pmatrix}f&g\\g&1-f\end{pmatrix}.
\end{equation}
It is a rank-one projector with global frame $(\cos\vartheta,\sin\vartheta)^{\mathsf T}$, hence $\Ch(K_0)=0$. Apply the converter to the target and catalyst while leaving the reference untouched. Since $g$ is supported in the inactive buffer, the target--reference output block vanishes, and the remaining covariance is
\begin{equation}
 K_1=\begin{pmatrix}
 f&U_{CC}g\\\overline{U_{CC}}g&1-f
 \end{pmatrix}.
\end{equation}
Where $g\ne0$, $|U_{CC}|=1$, so $K_1$ is again a rank-one projector with the same two scalar marginals. Smooth unitary invariance and additivity of the total occupied-bundle Chern number give
\begin{equation}
 \Ch(K_1)=-\Ch(P).
\end{equation}
After $M$ ideal uses the cross entry is $U_{CC}^M g$ and $\Ch(K_M)=-M\Ch(P)$. Each output target remains pure and therefore decoupled from the catalyst--reference system. Exact reuse of the catalyst density operator is consistent with this accumulation of topology in its reference correlations. It must not be upgraded to preservation of a specified purification. The original pure-metal resource has no such mixed-state qualification.

%% file: c122_manuscript.bbl
\begin{thebibliography}{21}
\providecommand{\natexlab}[1]{#1}
\providecommand{\url}[1]{\texttt{#1}}
\expandafter\ifx\csname urlstyle\endcsname\relax
  \providecommand{\doi}[1]{doi: #1}\else
  \providecommand{\doi}{doi: \begingroup \urlstyle{rm}\Url}\fi

\bibitem[Stephen et~al.(2025)Stephen, Nandkishore, and Zhang]{stephen2025}
David~T. Stephen, Rahul Nandkishore, and Jian-Hao Zhang.
\newblock Many-body quantum catalysts for transforming between phases of
  matter.
\newblock \emph{PRX Quantum}, 6:\penalty0 020353, 2025.
\newblock \doi{10.1103/PRXQuantum.6.020353}.
\newblock URL \url{https://arxiv.org/abs/2410.23354v2}.
\newblock arXiv:2410.23354v2.

\bibitem[Gong and Guaita(2022)]{gong2022}
Zongping Gong and Tommaso Guaita.
\newblock Topology of quantum {Gaussian} states and operations.
\newblock arXiv:2106.05044v2, 2022.
\newblock URL \url{https://arxiv.org/abs/2106.05044v2}.

\bibitem[van Luijk et~al.(2025)van Luijk, Stottmeister, and
  Wilming]{vanluijk2025}
Lauritz van Luijk, Alexander Stottmeister, and Henrik Wilming.
\newblock Critical fermions are universal embezzlers.
\newblock \emph{Nature Physics}, 21:\penalty0 1141--1146, 2025.
\newblock \doi{10.1038/s41567-025-02921-w}.
\newblock URL \url{https://arxiv.org/abs/2406.11747v2}.
\newblock Manuscript read: arXiv:2406.11747v2 (2024).

\bibitem[Yadin et~al.(2022)Yadin, Jee, Sparaciari, Adesso, and
  Serafini]{yadin2022}
Benjamin Yadin, Hyejung~H. Jee, Carlo Sparaciari, Gerardo Adesso, and Alessio
  Serafini.
\newblock Catalytic {Gaussian} thermal operations.
\newblock \emph{Journal of Physics A: Mathematical and Theoretical},
  55:\penalty0 325301, 2022.
\newblock \doi{10.1088/1751-8121/ac7e09}.
\newblock URL \url{https://arxiv.org/abs/2112.05540v1}.
\newblock Manuscript read: arXiv:2112.05540v1 (2021).

\bibitem[D'Alessio and Rigol(2015)]{dalessio2015}
Luca D'Alessio and Marcos Rigol.
\newblock Dynamical preparation of {Floquet Chern} insulators.
\newblock \emph{Nature Communications}, 6:\penalty0 8336, 2015.
\newblock \doi{10.1038/ncomms9336}.
\newblock URL \url{https://arxiv.org/abs/1409.6319v3}.
\newblock Manuscript read: arXiv:1409.6319v3 (2016).

\bibitem[Dubail and Read(2015)]{dubail2015}
J{\'e}r{\^o}me Dubail and N.~Read.
\newblock Tensor network trial states for chiral topological phases in two
  dimensions and a no-go theorem in any dimension.
\newblock \emph{Physical Review B}, 92:\penalty0 205307, 2015.
\newblock \doi{10.1103/PhysRevB.92.205307}.
\newblock URL \url{https://arxiv.org/abs/1307.7726v4}.
\newblock arXiv:1307.7726v4.

\bibitem[Read(2017)]{read2017}
N.~Read.
\newblock Compactly-supported {Wannier} functions and algebraic {$K$}-theory.
\newblock \emph{Physical Review B}, 95:\penalty0 115309, 2017.
\newblock \doi{10.1103/PhysRevB.95.115309}.
\newblock URL \url{https://arxiv.org/abs/1608.04696v3}.
\newblock arXiv:1608.04696v3.

\bibitem[Goldstein(2019)]{goldstein2019}
Moshe Goldstein.
\newblock Dissipation-induced topological insulators: A no-go theorem and a
  recipe.
\newblock \emph{SciPost Physics}, 7:\penalty0 067, 2019.
\newblock \doi{10.21468/SciPostPhys.7.5.067}.
\newblock URL \url{https://arxiv.org/abs/1810.12050v2}.
\newblock arXiv:1810.12050v2.

\bibitem[Bachmann et~al.(2026)Bachmann, Du, and Fraas]{bachmann2026}
Sven Bachmann, Zhiqian Du, and Martin Fraas.
\newblock Free {Fermion} frustration-free models have zero {Hall} conductance.
\newblock arXiv:2610.21172v1, 2026.
\newblock URL \url{https://arxiv.org/abs/2610.21172v1}.

\bibitem[Bhuiyan et~al.(2026)Bhuiyan, Pan, and Jian]{bhuiyan2026}
Asadullah Bhuiyan, Haining Pan, and Chao-Ming Jian.
\newblock Free-fermion dynamics with measurements: Topological classification
  and adaptive preparation of topological states.
\newblock \emph{Physical Review Research}, 8:\penalty0 023147, 2026.
\newblock \doi{10.1103/nk38-ygyq}.
\newblock URL \url{https://arxiv.org/abs/2507.13437v3}.
\newblock Manuscript read: arXiv:2507.13437v3 (22 May 2026), preparation and
  finite-range discussion.

\bibitem[Wang(2026)]{wang2026}
Xinjun Wang.
\newblock Locality bounds on errors in preparing {Chern} states.
\newblock Author-uploaded preprint, dated 29 August 2026, 2026.
\newblock URL
  \url{https://www.researchgate.net/publication/413753547_Locality_bounds_on_errors_in_preparing_Chern_states}.
\newblock Full manuscript text read from the author's upload of 30 August 2026;
  repository DOI listed by that source: 10.5281/zenodo.22163701.

\bibitem[Bhowmik et~al.(2016)Bhowmik, Ray, and Sen]{bhowmik2016}
Mithun Bhowmik, Swagato~K. Ray, and Suparna Sen.
\newblock Around uncertainty principles of {Ingham}-type on {$\mathbb R^n$},
  {$\mathbb T^n$} and two step nilpotent {Lie} groups.
\newblock arXiv:1605.09616v1, 2016.
\newblock URL \url{https://arxiv.org/abs/1605.09616v1}.

\bibitem[Bierstone and Milman(2001)]{bierstone2001}
Edward Bierstone and Pierre~D. Milman.
\newblock Resolution of singularities in {Denjoy--Carleman} classes.
\newblock arXiv:math/0108204v1, 2001.
\newblock URL \url{https://arxiv.org/abs/math/0108204v1}.
\newblock Theorem 5.9 and the class hypotheses in Sections 2--4.

\bibitem[Bittel et~al.(2025)Bittel, Mele, Eisert, and Leone]{bittel2025}
Lennart Bittel, Antonio~Anna Mele, Jens Eisert, and Lorenzo Leone.
\newblock Optimal trace-distance bounds for free-fermionic states: Testing and
  improved tomography.
\newblock \emph{PRX Quantum}, 6:\penalty0 030341, 2025.
\newblock \doi{10.1103/pzx6-nkfb}.
\newblock URL \url{https://arxiv.org/abs/2409.17953v3}.
\newblock Manuscript read: arXiv:2409.17953v3 (9 October 2025), perturbation
  bounds.

\bibitem[Carlen(2026)]{carlen2026}
Eric~A. Carlen.
\newblock The structure of gauge invariant {Gaussian} quantum operations on
  finite {Fermion} systems.
\newblock arXiv:2605.00784v3, 2026.
\newblock URL \url{https://arxiv.org/abs/2605.00784v3}.
\newblock Accepted for Advanced Nonlinear Studies; saved comparisons include v2
  and v3; review used relevant v3 sections.

\bibitem[Nazarov et~al.(2004)Nazarov, Sodin, and Volberg]{nsv2004}
Fedor Nazarov, Mikhail Sodin, and Alexander Volberg.
\newblock Lower bounds for quasianalytic functions, {I}. how to control smooth
  functions?
\newblock \emph{Mathematica Scandinavica}, 95:\penalty0 59--79, 2004.
\newblock URL \url{https://arxiv.org/abs/math/0208233v2}.
\newblock Manuscript read: arXiv:math/0208233v2 (2003), Theorem B.

\bibitem[Haah et~al.(2020)Haah, Hastings, Kothari, and Low]{hhkl2020}
Jeongwan Haah, Matthew~B. Hastings, Robin Kothari, and Guang~Hao Low.
\newblock Quantum algorithm for simulating real time evolution of lattice
  {Hamiltonians}.
\newblock arXiv:1801.03922v4, 2020.
\newblock URL \url{https://arxiv.org/abs/1801.03922v4}.
\newblock Manuscript version containing the local patch decomposition, Lemma 6.

\bibitem[Clements et~al.(2016)Clements, Humphreys, Metcalf, Kolthammer, and
  Walmsley]{clements2016}
William~R. Clements, Peter~C. Humphreys, Benjamin~J. Metcalf, W.~Steven
  Kolthammer, and Ian~A. Walmsley.
\newblock An optimal design for universal multiport interferometers.
\newblock \emph{Optica}, 3:\penalty0 1460--1465, 2016.
\newblock \doi{10.1364/OPTICA.3.001460}.
\newblock URL \url{https://arxiv.org/abs/1603.08788v2}.
\newblock Manuscript read: arXiv:1603.08788v2 (2017).

\bibitem[Son et~al.(2026)Son, Ganardi, Minagawa, Buscemi, Lie, and Ng]{son2026}
Jeongrak Son, Ray Ganardi, Shintaro Minagawa, Francesco Buscemi, Seok~Hyung
  Lie, and Nelly H.~Y. Ng.
\newblock Catalytic channels are the only noise-robust catalytic processes.
\newblock \emph{Physical Review Letters}, 136:\penalty0 050202, 2026.
\newblock \doi{10.1103/pc1j-bd5y}.
\newblock URL \url{https://arxiv.org/abs/2412.06900v2}.
\newblock Manuscript read: arXiv:2412.06900v2 (7 January 2026), definitions and
  central fact.

\bibitem[Fukui et~al.(2005)Fukui, Hatsugai, and Suzuki]{fukui2005}
Takahiro Fukui, Yasuhiro Hatsugai, and Hiroshi Suzuki.
\newblock {Chern} numbers in discretized {Brillouin} zone: Efficient method of
  computing (spin) {Hall} conductances.
\newblock \emph{Journal of the Physical Society of Japan}, 74:\penalty0
  1674--1677, 2005.
\newblock URL \url{https://arxiv.org/abs/cond-mat/0503172v2}.
\newblock arXiv:cond-mat/0503172v2.

\bibitem[Simon(2018)]{simon2018kato}
Barry Simon.
\newblock Tosio {Kato}'s work on non-relativistic quantum mechanics: part 1.
\newblock \emph{Bulletin of Mathematical Sciences}, 8:\penalty0 121--232, 2018.
\newblock \doi{10.1007/s13373-018-0118-0}.
\newblock URL
  \url{https://link.springer.com/article/10.1007/s13373-018-0118-0}.
\newblock Section 5, Theorem 5.1 and Eqs. (5.2), (5.10), (5.14).

\end{thebibliography}
